\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,booktabs,array}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{fancyhdr}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}\newtheorem*{definition}{Definition}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\intt}{\operatorname{int}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\ext}{\operatorname{ext}}

\newcommand{\Aut}{\operatorname{Aut}}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\W}{\mathsf{W}}

\newcommand{\LT}{\mathsf{L}}
\usepackage{tikz}
\newcommand{\Pbase}{\mathsf{P}}

\newcommand{\face}{\operatorname{face}}
\newcommand{\lin}{\operatorname{span}}
\newcommand{\Herm}{\operatorname{Herm}}
\newcommand{\Fil}{\mathcal{G}}
\newcommand{\Pos}{\mathcal{P}}
\hypersetup{pdfauthor={Yangcheng Li},pdftitle={Quantum Reconstruction from Ordinary Purification Convertibility},pdfsubject={Operational foundations and homogeneous tensor cones},pdfdisplaydoctitle=true}
\title{\vspace{-1.6em}\bfseries Quantum Reconstruction from Ordinary\\[.15em] Purification Convertibility}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle
\thispagestyle{plain}
\vspace{-1.1em}
\begin{abstract}
Purification postulates often require a reversible channel between any two purifications of the same state on a common auxiliary system. We allow a deterministic channel chosen separately for each ordered pair. In a finite-dimensional causal operational theory with local equivalence, suppose that every state has a pure extension on a possibly state-dependent auxiliary. For every system $X$, including composites, require ordinary conversion for each ordered pair of pure states on $XX$ with equal first marginal. We prove that these conditions characterize complex quantum theory on the given systems, including all finite instruments. The proof constructs a dilation whose image remains a face in the presence of an arbitrary reference. Recovery at a pure control state then gives two opposite infinitesimal changes of a physical filter, without choosing purifications continuously. A geometric step classifies a homogeneous cone from one swap-invariant homogeneous tensor square admitting a transitive local action and positive products of states and of dual functionals. Reversible comparison and purification on a copy follow from the resulting representation.
\end{abstract}
\noindent\textbf{Keywords}\enspace purification, operational theories, homogeneity, tensor cones, quantum instruments.

\section{Introduction}
Two preparations can agree on everything accessible to one laboratory and differ in their correlations with a second laboratory. How much control must the second laboratory have to explain the quantum formalism? A familiar answer, encoded in purification with reversible uniqueness, asks for a reversible device taking one pure preparation to the other. Here the device may discard information. A device for the reverse task must exist, but the two devices can act quite differently away from the specified inputs.

The distinction matters even within quantum theory. If the first marginal is pure, a replacement channel on the second system can accomplish a specified conversion while erasing all information about its input. Running another replacement in the opposite direction does not invert the first channel. Our question concerns the consequences of having such conversions available for \emph{every} pair, across a theory closed under composition.

\paragraph{Relation to earlier reconstructions.}
Operational derivations of quantum theory include those of Hardy, Chiribella, D'Ariano and Perinotti (CDP), and Masanes and M\"uller \cite{hardy,cdp2,masanes}. CDP purification combines existence with uniqueness up to a reversible transformation \cite{cdp}. Nakahira \cite[Theorems~1 and~2]{nakahira} obtains the full formalism from local equivalence with either CDP purification or a version on a fixed equivalent system. We retain the finite causal framework and the operational target of that work. Our question is whether the comparison devices need to be reversible in the hypotheses.

\paragraph{Which pairs are tested?}
For each type $X$ we test the doubled system $XX$, even when $X$ is itself composite. Existence is required separately and can use a different auxiliary for every state. Padding makes this combination effective for two unrelated auxiliary types (Lemma~\ref{lem:pad}). A test restricted to a designated purifying type for each input would lack this argument. In particular, the fixed-system counterexample in \cite[Counterexample~1 and Appendix~G]{nakahira} compares purifications on a designated auxiliary that need not be equivalent to the input. It does not guarantee the doubled-system comparison for a padded input. The conclusion below implies reversible uniqueness, so no strict inclusion of the resulting classes of theories is asserted.

\paragraph{Contribution and companion papers.}
Our result concerns exact purification with ordinary comparison. The main steps specific to this paper are the recovery and filter argument without a transitivity postulate and the classification using a homogeneous tensor square. The dense-existence paper \cite{li3} assumes transitivity of the reversible closure on pure states and derives matrix geometry without comparison. Once it recovers exact existence, its conclusion about actual instruments with comparison also follows from Theorem~\ref{thm:main} here. The arguments share local tomography, compatible matrix coordinates, and the use of a flagged extension to implement an instrument. These steps are included for completeness, with their antecedents identified below.

The examples in \cite{li4} satisfy ordinary comparison but fail both exact existence and pure-state transitivity. They show why density alone cannot replace existence in the present argument. The optimization in \cite{li2} starts with all quantum channels available and quantifies conversion at unequal marginals. None of these companion papers is an input to our proof.

\paragraph{Proof strategy.}
Theorem~\ref{thm:main} has two main ingredients. The first is operational. Starting from conditional preparations, we embed an input cone as a face of a larger output cone, also in the presence of a reference. This permits exact recovery on one prescribed control state. A discrimination experiment with a correction for false positives exposes each pure state. Opposite secants at moving pure states then yield the generators of a transitive group of filters (Theorem~\ref{thm:homogeneous}). The use of infinitesimal filters and exponentiation has a precedent in \cite[Lemmas~49--51 and Proposition~52]{nakahira}. In particular, Lemma~49 of that work takes differences of nearby reversible devices. Our Lemma~\ref{lem:secants} takes differences of preparations. Lemma~\ref{lem:program} and Proposition~\ref{prop:generators} transfer these differences to maps on a fixed system. This distinction matters because at this stage we have no infinite family of reversible channels.

The second ingredient is geometric. Homogeneity with pure transitivity implies Jordan structure \cite{barnum2023}, and locally tomographic composites of Jordan systems have been studied in \cite{bw}. Pure transitivity is unavailable at this point in our argument. Theorem~\ref{thm:square} uses the action of local filters on one homogeneous tensor square. We put a diagonal scaling into compatible coordinates and compare the two opposite pairs of a rectangle of product rays. Dual and primal norm inequalities force the same dimension on the two pairs. The ordering in the matrix realization then selects a two-dimensional real space for each nonzero off-diagonal block. The final choice of complex orientations and the identification of operations follow \cite[Lemmas~44 and E2]{nakahira}. We include these steps to check the application of the earlier results to the present assumptions.

\paragraph{Scope of the cone comparison.}
Ono and Umekawa \cite[Theorem~S5.25]{ono} obtain compatible complex matrix algebras in an operational theory whose cones, including the composite cones, are already symmetric and whose bipartite cones obey the maximal tensor bound. Their theorem also treats uniqueness of the representations. Our Theorem~\ref{thm:square} starts from homogeneity on one system and its square, with a lifted transitive subgroup and the two product inclusions. It does not assume self-duality. Its conclusion concerns order isomorphisms. Consistency across systems requires a further argument in Section~\ref{sec:orientation}. Campidell and Netzer \cite{camp} study purifiability of elements of cones, including interior points of indecomposable homogeneous cones. Existence at interior points alone would leave the boundary comparisons in our operational proof unjustified.

\section{Operational setting and main result}\label{sec:intro}

\paragraph{Framework.}
We work in the finite-dimensional causal operational-probabilistic framework of \cite[App.~A]{nakahira}. It includes a trivial system, finite composites and swaps, sequential and parallel composition, classical randomization, conditioning and coarse-graining. Normalized states form compact convex bases. States and effects separate one another. Each system has a unique deterministic effect $u_A$, with $u_{AB}=u_A\otimes u_B$. As in \cite[Assumption~(9)]{nakahira}, some system has two perfectly distinguishable states, so finite classical flags can be encoded in tensor powers. The assumptions apply to every system, including composites. No closure postulate for pure states or unrestricted set of transformations is imposed.

Let $V_A$ be the real state space, $C_A$ its closed pointed generating cone, $\Omega_A=\{x\in C_A:u_A(x)=1\}$, and $P_A=\ext\Omega_A$. For normalized states, internality means membership in $\relint\Omega_A=\Omega_A\cap\intt C_A$. A subnormalized state is positive with normalization at most one. Write $C_A^*$ for the mathematical dual cone, $E_A\subseteq C_A^*$ for the cone generated by physical effects, and $\Pos(A,B)$ for the cone generated by physical events. By randomization, any nonzero element of a physical cone is proportional to a physical event. A channel is a deterministic physical transformation. A purification of $\rho_A$ is a state $\Psi\in P_{AB}$ with $(\id_A\otimes u_B)\Psi=\rho_A$. A general extension satisfies the same equation without the purity condition.

\paragraph{Events and tests.}
A test from $A$ to $B$ is a finite family of transformations indexed by classical outcomes. Discarding its outcome gives a channel. An event is a member of such a test. A measurement has trivial output system, and an effect is one of its events. A binary effect is the event labelled one in a two-outcome measurement. Coarse-graining the other outcomes makes every effect binary in this sense. We use circuit equality, so equal events remain equal with any reference present. Product preparations and product tests give products of probabilities on independent inputs. We work with operational equivalence classes and extend affine mixtures linearly. Equivalently, on a positive input of mass $t>0$ a transformation is $t$ times its value on the normalized input. Additivity on the cone gives a unique linear extension to its span. We denote a joint system by $AB$. The canonical reassociations and swaps are reversible circuit identifications that send product preparations to the corresponding regrouped or permuted products. In particular they take the \emph{entire} joint state cone onto the corresponding cone. No matrix implementation of these identifications is assumed. We use $u_A(x)$ for the mass of $x\in C_A$ and write $x\le y$ if $y-x\in C_A$. The unit $u_A$ is strictly positive on nonzero positive elements. A normalized state is pure if it is extreme. A reversible channel is one with a two-sided channel inverse. An event represents an unnormalized branch. Division by a state-dependent success probability is not an operation on the linear space of events.

\paragraph{Meaning of the conclusion.}
For each existing system $A$ we seek a real linear order isomorphism onto the Hermitian matrices of some size $r_A$ with positive semidefinite cone, carrying $u_A$ to trace. Effects then have probabilities $\Tr(E\rho)$, $0\le E\le I$. Product identifications must be compatible with the complex tensor product, allowing a unitary choice of basis on each output. Events must be exactly the completely positive trace-nonincreasing maps. A finite family must be an instrument exactly when its members are completely positive and their sum is trace preserving. The identification of events with maps is one-to-one on operational equivalence classes. Product identifications intertwine parallel composition, and discarding a subsystem is represented by partial trace. These requirements specify actual tests, including their normalizations.

\begin{definition}[Operational conditions]
\leavevmode
\begin{description}
\item[$\LT$.] Channels with identical statistics on all standalone state--effect pairs are operationally equal.
\item[$\mathsf E$.] For every system $A$, each $\rho\in\Omega_A$ has a purification on some $AB$, where $B$ can depend on $\rho$.
\item[$\mathsf C$.] For every system $X$ and every ordered pair $\Psi,\Phi\in P_{XX}$ with the same first marginal, there exists a channel $T:X\to X$ satisfying
\[
 \Phi=(\id_X\otimes T)\Psi .
\]
\item[$\Pbase$.] The conjunction of $\mathsf E$ and $\mathsf C$.

\item[$\W$.] This is $\Pbase$ with the stronger existence clause $B=A$ for every state. The comparison clause is unchanged.
\end{description}
\end{definition}

The comparison in $\Pbase$ is tested only on doubled systems. Lemma~\ref{lem:pad} makes it equivalent under $\LT$ to ordinary conversion even between different auxiliary systems. Applying the clause in both orders permits different channels. No inverse relation or continuity of their choice is required. For clarity, let $\mathcal M_A=\bigcup_B(\id_A\otimes u_B)P_{AB}$. The existence clause is $\mathcal M_A=\Omega_A$ for every $A$, including composites and boundary states. The condition $\mathsf D$ of dense purification requires $\overline{\mathcal M_A}=\Omega_A$ for every $A$. It allows the auxiliary to depend also on the requested accuracy. Neither statement requires a continuous choice of witnesses. In the comparison clause the channel is chosen \emph{after} the ordered pair has been specified, and the equality must be attained.

\paragraph{Closures.}
The closure in $\mathsf D$ is taken on the retained system after the union over auxiliaries. The condition $\mathsf T$ in \cite{li3} concerns the action on $P_A$ of the closure of physical reversible channels at fixed $A$ in the base automorphism group. We do not impose it. In linear coordinates supplied by Lemma~\ref{lem:local}, the closure of the rescaled event cone is $\mathcal Q(A,B)=\overline{\Pos(A,B)}$. Proposition~\ref{prop:closed} proves $\Pos(A,B)=\mathcal Q(A,B)$ under our hypotheses. Closing tuples of actual test branches with fixed labels is a different operation and is not used to obtain the instruments in Theorem~\ref{thm:main}.

\begin{theorem}[Ordinary conversion with arbitrary purifying systems]\label{thm:main}
In the stated framework, the following conditions are equivalent.
\begin{enumerate}
\item $\LT+\Pbase$.
\item $\LT+\W$.
\item The theory admits the finite-dimensional complex quantum representation specified above, including compatible tensor products, all completely positive trace-nonincreasing maps and all finite quantum instruments (cf.\ \cite[Definition~28 and Lemma~30]{nakahira}).
\end{enumerate}
In particular any two pure purifications on a common auxiliary system with the same first marginal admit a reversible comparison on that system.
\end{theorem}

The list of systems need not contain every matrix size. Neither a common purifying system for different states nor any initial closedness of pure-state sets is required. In particular, the rank and reversibility statements of Corollary~\ref{cor:binary} follow without an independent compression postulate.
\subsection{From channel equality to local tomography}\label{sec:tomo}
We give the reduction explicitly, since tensor coordinates enter every subsequent step. It uses the same local-equivalence implication as \cite[App.~B.1]{nakahira}.

\begin{lemma}[Linear representation of events]\label{lem:local}
Under $\LT$, $V_{AB}=V_A\otimes_{\R} V_B$ canonically via products. Transformations are identified by their linear maps on input states, and parallel composition acts by the tensor product of these maps.
\end{lemma}
\begin{proof}
On $A$ choose a finite informationally complete measurement $(f_i)$ by randomizing over a spanning family of binary tests, retaining all labels. Write $Fx=(f_i(x))_i$. Choose any left inverse $L$ of $F$ and an internal normalized $\omega$. The columns $v_i$ of
\[
 L+\omega(\mathbf 1^{\mathsf T}-u_A L)
\]
have mass one and satisfy $\sum_i v_i f_i=\id$ as linear maps, since $\mathbf 1^{\mathsf T}F=u_A$. The $v_i$ may be signed. For sufficiently small $0<\epsilon<1$, all $\omega_i=(1-\epsilon)\omega+\epsilon v_i$ are normalized states. Measuring $(f_i)$ and preparing $\omega_i$ agrees on standalone inputs with the random channel $(1-\epsilon)\omega u_A+\epsilon\id_A$. Local equivalence equates the two channels with arbitrary reference $B$. Thus for a joint state $z$ and $z_i=(f_i\otimes\id_B)z$,
\[
 (1-\epsilon)\omega\otimes\sum_i z_i+\epsilon z
       =\sum_i\omega_i\otimes z_i,\qquad
 z=\sum_i v_i\otimes z_i .
\]
Here products on the right denote the bilinear operational product, before any assertion of spanning. Product effects separate the abstract tensor product because local effects span the dual spaces. This proves both surjectivity and injectivity. Linearity on product preparations now gives the stated rule for parallel composition. Two events agreeing locally therefore agree on every joint state and in every surrounding circuit.
\end{proof}

\section{From ordinary comparison to physical filters}\label{sec:operational}

Throughout this section assume $\LT+\Pbase$. Appendix~\ref{app:copy} gives a shorter argument under the additional copy assumption. For a cone $C$ write $\face_C(x)$ for the smallest face containing $x$. Its positive elements are exactly the $y$ satisfying $y\le t x$ for some $t\ge0$. Indeed the elements dominated by multiples of $x$ form a face containing $x$, and every face containing $x$ contains them by heredity. If a positive element lies in the span of the face, express it as a difference of two elements of the face. It is dominated by the first and hence lies in the face. Thus the face equals $C\cap\lin\face_C(x)$ and is closed.

\begin{lemma}[Products and padding]\label{lem:pad}
Under $\LT$, products of pure states are pure and products of internal states are internal. Under $\LT$ and the comparison clause of $\Pbase$, two pure purifications of the same state, even on different purifying systems, are connected by an ordinary channel on the purifying side.
\end{lemma}
\begin{proof}
If a bipartite normalized state has pure marginal $\alpha$, conditioning on each outcome of any measurement on the other system gives a substate proportional to $\alpha$. Local tomography and effect separation then imply the state is $\alpha\otimes\beta$, where $\beta$ is the other marginal. Applying this observation to the components of a convex decomposition of a pure product proves product purity. For internal $\rho,\beta$, a nonzero dual functional nonnegative on $C_{AB}$ cannot vanish on $\rho\otimes\beta$. Indeed for every positive $x,y$ we have $\rho\geq t x$ and $\beta\geq s y$ for suitable $t,s>0$, hence $\rho\otimes\beta\geq ts x\otimes y$. Vanishing on the product would force vanishing on a spanning set.

Now let $\Psi_{AB}$ and $\Phi_{AC}$ purify $\rho_A$. Put $R=ABC$. Choose fixed pure padding states on each required copy of $A,B,C$. On the first copy of $R$ pad the $A$ marginal with the same pure states $b,c$. On the second copy, retain $B$ for $\Psi$ and $C$ for $\Phi$, padding the other slots with pure states. The padded states are pure on $RR$ and have common first marginal $\rho\otimes b\otimes c$. By the comparison clause a channel on the second $R$ maps the first padded state to the second. Preparing the required padding at its input and discarding the unused outputs gives a channel $\Lambda:B\to C$ with $(\id_A\otimes\Lambda)\Psi=\Phi$.
\end{proof}

\begin{lemma}[Universal extensions and finite steering]\label{lem:steer}
Under $\LT+\Pbase$, any pure purification $\Psi_{AB}$ of $\rho_A$ can produce any normalized extension $\xi_{AF}$ of $\rho$ by a channel $B\to F$. For every finite decomposition $\rho=\sum_i x_i$ into positive states there is a physical measurement $(b_i)_i$ on $B$ with $(\id_A\otimes b_i)\Psi=x_i$.
\end{lemma}
\begin{proof}
Apply exact existence to the system $AF$ and the particular state $\xi_{AF}$. Obtain a pure $\Theta_{AFD}$ with $\Theta_{AF}=\xi_{AF}$. Thus $\Theta_A=\rho_A$ exactly. Lemma~\ref{lem:pad} supplies a channel $\Lambda:B\to FD$ taking $\Psi$ to $\Theta$. Discarding $D$ gives the requested channel. To steer an ensemble, use the extension $\sum_i x_i\otimes f_i$, with $f_i$ distinguishable normalized flags, and read the flag measurement after the resulting channel.
\end{proof}
These steps adapt the purification-comparison and ensemble-steering arguments of \cite{cdp,bgw,nakahira} to ordinary channel conversions. These proofs use no closedness assumption on pure states. Lemma~\ref{lem:steer} is the first use of exact existence in the forward proof. Padding alone compares two existing pure extensions. A sequence with $\Theta^{(n)}_{AF}\to\xi$ can have $\Theta^{(n)}_A\ne\rho_A$ at every index. In that case comparison with the fixed $\Psi$ is unavailable, even when $\rho_A$ itself is purifiable.

\subsection{Faithfulness and refinement on arbitrary auxiliary systems}

For a pure state $\Psi_{AB}$ with marginals $\rho,\beta$, write
\[
 L:V_B^*\longrightarrow V_A,\qquad Lb=(\id_A\otimes b)\Psi.
\]
Its transpose $L^{\mathsf T}$ is the correlation map with the parties exchanged. Steering in both directions gives
\begin{equation}\label{eq:both}
 L(E_B)=\face_{C_A}(\rho),\qquad
 L^{\mathsf T}(E_A)=\face_{C_B}(\beta).
\end{equation}
Indeed the order intervals under the marginals generate precisely these faces. In particular if $\rho$ is internal, $L$ is onto and $L^{\mathsf T}$ is injective. Equality of two maps after acting on the $A$ side of $\Psi$ therefore implies equality on $V_A$, and hence operational equality by $\LT$. The linear identity here is $(T-S)L=0$, so surjectivity gives $T=S$. We call this property faithfulness on $A$. In particular this is an injectivity assertion on the full space of linear maps with fixed domain and codomain. It does not require an operational implementation of the inverse of $L$.

\begin{lemma}[Universal refinement realization]\label{lem:refine}
Under $\LT+\Pbase$, let $\Psi_{AB}$ be any pure purification of a normalized state and $\beta=(u_A\otimes\id_B)\Psi$. For every $z\in C_{CB}$ with $\tau=(u_C\otimes\id_B)z\leq\beta$, there is a physical transformation $K:A\to C$ with $(K\otimes\id_B)\Psi=z$.
\end{lemma}
\begin{proof}
Choose normalized $\gamma_C$ and define the normalized extension of $\beta$
\begin{equation}
\xi_{CB}=z+\gamma_C\otimes(\beta-\tau).
\end{equation}
Choose a pure purification $\Theta_{DCB}$ of $\xi$. Steering gives a physical effect $d$ on $D$ with $(d\otimes\id_{CB})\Theta=z$. Both $\Theta$ and $\Psi$ purify $\beta$ (with the appropriate swaps), so Lemma~\ref{lem:pad} supplies a channel $\Lambda:A\to DC$ mapping one to the other on the purifying side. Set $K=(d\otimes\id_C)\Lambda$.
\end{proof}

\begin{proposition}[Closed transformation cones]\label{prop:closed}
For any purification of an internal $\rho_A$, and any output system $C$,
\begin{equation}\label{eq:choicone}
 \Pos(A,C)=\big\{T:V_A\to V_C\ \text{linear}\ \big|\ 
   (T\otimes\id_B)\Psi\in C_{CB},\quad
   (u_C T\otimes\id_B)\Psi\in\face_{C_B}(\beta)\big\}.
\end{equation}
Consequently every $\Pos(A,C)$, in particular $E_A$, is closed.
\end{proposition}
\begin{proof}
A physical event produces a positive state with marginal dominated by $\beta$, and rescaling gives the forward inclusion. For the reverse inclusion scale $T$ by a sufficiently small positive number so that the marginal is dominated by $\beta$. Apply Lemma~\ref{lem:refine} and faithfulness. Both cone conditions on the right are closed in the ordinary finite-dimensional topology. Here $\Psi$ and its purifying system $B$ are fixed once for the chosen input $A$. Only the rescaled event cone is being characterized. Its closedness by itself gives neither physical normalization of its elements nor joint implementability of separately specified branches.
\end{proof}

Once the full effect cone is established below, a linear map positive on extension by all allowed systems and satisfying $u_C T\le u_A$ is an actual event. Indeed $u_A-u_CT\in C_A^*=E_A$ then gives a positive conditional vector on $B$, so the output marginal is dominated by $\beta$ without rescaling. Lemma~\ref{lem:refine} and faithfulness apply directly. A family of such maps summing to a deterministic one is an instrument. Indeed the sum of their images of $\Psi$ with distinguishable flags attached is an extension of $\beta$. Lemma~\ref{lem:steer} realizes it by a channel, and reading the flags and using faithfulness recovers the given maps. This reasoning uses positivity relative to the operational state cones.

\subsection{The filter group}

Define
\[
 \Fil_A=\{g\in\mathrm{GL}(V_A):g,g^{-1}\in\Pos(A,A)\}.
\]
It is a closed subgroup of $\mathrm{GL}(V_A)$ by Proposition~\ref{prop:closed}. Every $g\in\Fil_A$ is a cone automorphism and $g\otimes\id_R$ is an automorphism of $C_{AR}$ for every $R$, by parallel composition in both directions. These filters can require postselection.

\paragraph{Duality from physical homogeneity.}

\begin{lemma}[Transitivity on the dual]\label{lem:dualtrans}
For any proper cone $C$ a subgroup $G\subseteq\Aut(C)$ is transitive on $\intt C$ if and only if its pullbacks are transitive on $\intt C^*$.
\end{lemma}
\begin{proof}
For $f\in\intt C^*$ set
\[
 F(f)=\log\int_C e^{-f(x)}\,dx,\qquad b(f)=-\nabla F(f)\in\intt C .
\]
Strict positivity on the compact unit section gives exponential domination locally in $f$, justifying differentiation. The vector $b(f)$ is the mean of the associated full-dimensional probability density. The Hessian of $F$ is its positive definite covariance form, so $b$ is injective. A change of variables gives $b(g^*f)=g^{-1}b(f)$. Given $f,h$ choose $g$ with $g b(f)=b(h)$, obtaining $g^*h=f$. The converse follows by applying the same argument to the dual cone and identifying the bidual with the original space.
\end{proof}

\begin{proposition}[Full effects and measurement realization]\label{prop:dual}
Under $\LT+\Pbase$, if every $\Fil_A$ is transitive on the interior, then $E_A=C_A^*$ and every finite positive family summing to $u_A$ is a measurement.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:dualtrans}, every interior dual functional equals $g^*u_A$ for some $g\in\Fil_A$, and so belongs to $E_A$. Closedness from Proposition~\ref{prop:closed} gives the entire dual cone. For $a_i\in C_A^*$ summing to $u_A$, take a purification of an internal $\rho_A$. The $L^{\mathsf T}a_i$ decompose $\beta$. Steering gives a measurement $(b_i)$ on $A$ with $L^{\mathsf T}b_i=L^{\mathsf T}a_i$. Injectivity yields $b_i=a_i$.
\end{proof}

With the additional copy assumption $\W$ and transitivity as in Proposition~\ref{prop:dual}, \eqref{eq:both} identifies $C_A^*$ with $C_A$ through an invertible $L_\rho$. An abstract order isomorphism to the dual alone does not imply symmetry, as illustrated by Ishi and Nomura \cite{ishi}. The additional fact used below is that the transitive filters on $A$ act on $AA$.

\section{Physical homogeneity with arbitrary purifying systems}\label{sec:program}

Assume $\LT+\Pbase$ throughout. The auxiliary systems purifying nearby states can be different and can have unbounded dimensions. We will take limits only on fixed input and output spaces. We first show that a channel controlled by a state of a system $D$ can be given an additional output recovering its input at a selected pure state of $D$. We call the controlling state a \emph{program}. We then use statistical discrimination to obtain infinitely many programs and extract two opposite first-order changes of a physical operation.

\subsection{Recovery at a constant output}\label{sec:programrecovery}

\begin{lemma}[Dilation onto a face]\label{lem:recover}
For any channel $N:X\to Z$, there are a system $F$ and channels $J:X\to ZF$ and $Q:ZF\to X$ with
\[
 (\id_Z\otimes u_F)J=N,\qquad QJ=\id_X.
\]
Moreover $J$ can be chosen so that for every $Y$ the image of $C_{XY}$ under $J\otimes\id_Y$ is a face of $C_{ZFY}$. In particular $J$ preserves purity with arbitrary side information.
\end{lemma}
\begin{proof}
Take a pure purification $\Psi_{XR}$ of an internal state $\omega_X$ and purify $(N\otimes\id_R)\Psi$, obtaining $\Theta_{ZFR}$ with an auxiliary $F$. Both states purify the same $R$ marginal by determinism of $N$. Lemma~\ref{lem:pad} gives $J$ and $Q$ taking one purification to the other in the two directions. Thus $(J\otimes\id_R)\Psi=\Theta$ and $(Q\otimes\id_R)\Theta=\Psi$. Tracing out $F$ in the first equality and substituting it into the second proves the two channel identities by faithfulness on $X$. This fixes $J$ and $Q$ before any choice of $Y$. The equality $QJ=\id_X$ gives a left inverse only. No identity on the entire output $ZF$ is needed. The state purified on $ZR$ can be on the boundary, even for an internal input on $X$.

For any system $Y$ take a pure purification $\Xi_{YS}$ of an internal state $\nu_Y$. The pure product $\Psi\otimes\Xi$ has internal $XY$ marginal by Lemma~\ref{lem:pad}. By \eqref{eq:both} its conditional cone under positive physical effects on $RS$ is all of $C_{XY}$. For a bipartite state $\eta$ with second system $RS$ let $L_\eta$ denote its conditional map on that system, reordering wires as needed. Contraction on $RS$ commutes with $J$ on $X$. Consequently
\[
 (J\otimes\id_Y)C_{XY}
 = (J\otimes\id_Y)L_{\Psi\otimes\Xi}(E_{RS})
 = L_{\Theta\otimes\Xi}(E_{RS})
 = \face_{C_{ZFY}}(J\omega_X\otimes\nu_Y).
\]
The last equality uses product purity and \eqref{eq:both} on the output cut. Both images use exactly the same physical effect cone $E_{RS}$, so neither inclusion requires access to the full mathematical dual. The left inverse gives injectivity. A linear isomorphism onto a face sends extreme rays to extreme rays of the ambient cone.
\end{proof}

\begin{lemma}[Recovery at a pure program]\label{lem:program}
Let $N:DA\to Z$ be a channel and $p\in P_D$. Suppose $N(p\otimes x)=\gamma\,u_A(x)$ for a fixed $\gamma\in\Omega_Z$. There is a channel $H:DA\to ZA$ with
\begin{equation}\label{eq:program}
 (\id_Z\otimes u_A)H=N,\qquad H(p\otimes x)=\gamma\otimes x \quad(x\in V_A).
\end{equation}
The first identity holds on all programs.
\end{lemma}
\begin{proof}
Use $J$ from Lemma~\ref{lem:recover} for $X=DA$. Take a pure purification $\Psi_{AR}$ of an internal state on $A$, with reference marginal $\beta_R$. The state
\[
 \Lambda_{ZFR}=(J\otimes\id_R)(p\otimes\Psi)
\]
is pure by the face assertion. Its $ZR$ marginal is $\gamma\otimes\beta$ by local tomography. Choose any pure purification $\Gamma_{ZT}$ of $\gamma$. The pure state $\Gamma_{ZT}\otimes\Psi_{AR}$ has the same $ZR$ marginal. Ordinary comparison gives a channel $F\to TA$ converting $\Lambda$ into that product. Discarding $T$ gives a channel $R_p:F\to A$. Put $H=(\id_Z\otimes R_p)J$. The first identity holds because $R_p$ is deterministic. For the second, both sides act identically on $\Psi$ and faithfulness gives equality on $V_A$.
\end{proof}

The face assertion is essential for this argument. For example, $x\mapsto x\otimes\mu$ for a mixed state $\mu$ has discarding as a left inverse. Its image cone fails the face test, as any nontrivial convex decomposition of $\mu$ shows. Its action on $p\otimes\Psi$ would then give no pure purification to compare. The recovery here is related to the connection between correctability and deletion in \cite{cdp}. Only ordinary conversion was used.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth,font=\small,
 gate/.style={draw=blue!48!black,fill=blue!4,rounded corners=1.8pt,minimum width=1.65cm,minimum height=.8cm,align=center}]
\node[gate,minimum height=1.96cm] (J) at (2,.05) {$J$};
\node[gate] (Q) at (5.65,-.52) {$R_p$};
\draw[->,thick] (-.38,.62) node[left] {$D:\ z$} -- (1.17,.62);
\draw[->,thick] (-.38,-.52) node[left] {$A:\ x$} -- (1.17,-.52);
\draw[->,thick] (2.83,.62) -- (7.45,.62) node[right] {$Z:\ N(z\otimes x)$};
\draw[->,thick] (2.83,-.52) -- node[above] {$F$} (4.82,-.52);
\draw[->,thick] (6.48,-.52) -- (7.45,-.52) node[right] {$A:\ x\ \text{if }z=p$};
\end{tikzpicture}
\caption{The upper output is prescribed on every program. At $p$ the two outputs are exactly $\gamma\otimes x$, including when the input is correlated with a reference. The recovery acts on $F$ alone.}
\label{fig:program}
\end{figure}

\subsection{Zero probabilities and pure-state exposure}\label{sec:exposure}

We first isolate the information constraint used in the argument. It does not require a topology on the collection of auxiliary systems.

\begin{lemma}[No residual record at an identity limit]\label{lem:norecord}
Suppose $M_n:A\to A$ are channels converging as linear maps to $\id_A$, and each $M_n$ admits a physical refinement $M_n=K_n+K'_n$. Every limit point of $u_AK_n$ is a scalar multiple of $u_A$.
\end{lemma}
\begin{proof}
Fix a pure purification $\Psi_{AR}$ of an internal state. The substates $(K_n\otimes\id_R)\Psi$ are bounded, and each is dominated by $(M_n\otimes\id_R)\Psi$. Any accumulation point is thus in $[0,\Psi]$, hence equals $c\Psi$ for some $c\in[0,1]$. Faithfulness makes the map $K\mapsto(K\otimes\id_R)\Psi$ injective with a continuous inverse on its image, so the corresponding subsequence of $K_n$ tends to $c\id_A$. Apply this argument along any convergent subsequence of $u_AK_n$.
\end{proof}

\begin{theorem}[Exposure by a physical test]\label{thm:exposure}
For each normalized pure state $p$ of any system $D$, a physical binary effect $b$ exists with
\[
 \{z\in\Omega_D:b(z)=0\}=\{p\}.
\]
Consequently no state cone contains a two-dimensional face and every nontrivial system has infinitely many normalized pure states.
\end{theorem}
\begin{proof}
Suppose $q\ne p$ is a normalized state such that every physical outcome vanishing at $p$ vanishes at $q$. The implication persists for $p^{\otimes n}$ and $q^{\otimes n}$ even for joint effects. Replace one input at a time, preparing the other inputs to obtain a physical effect on that one system.

Choose a system $A$ with perfectly distinguishable states $x_0,x_1$ and a binary effect $a$ satisfying $a(x_i)=i$. We construct channels $N_n:D^n A\to A$ constant on the program $p^{\otimes n}$ and approaching the identity on $q^{\otimes n}$. A binary test separating $p$ and $q$ exists by effect separation. Repeating it independently and thresholding the empirical frequency between the two means gives physical outcomes $d_n$ with
\[
 \alpha_n=d_n(p^{\otimes n})\longrightarrow0,\qquad
 \beta_n=d_n(q^{\otimes n})\longrightarrow1.
\]
The limiting relations follow from the law of large numbers. Exact constancy at $p^{\otimes n}$ requires an additional correction.

Fix an internal normalized state $\omega$ on $A$ and put $D_\omega(x)=\omega\,u_A(x)$. For sufficiently small $\alpha\ge0$ the map
\begin{equation}\label{eq:cancel}
 B_\alpha=\frac{D_\omega-\alpha\id_A}{1-\alpha}
\end{equation}
is a physical measure-and-prepare channel. Indeed use the measurement $(f_j)$ and mass-one reconstruction vectors $v_j$ from Lemma~\ref{lem:local}. On outcome $j$, prepare $(\omega-\alpha v_j)/(1-\alpha)$, a normalized positive state for sufficiently small $\alpha$ by internality and finiteness. Indeed summing these preparations against the probabilities $f_j(x)$ gives $(\omega u_A(x)-\alpha x)/(1-\alpha)$. The single upper threshold on $\alpha$ depends only on $\omega$ and the finite list $(v_j)$, independent of $n$. This implements \eqref{eq:cancel} without subtracting physical events in a circuit.

For large $n$ let $N_n$ apply the identity if $d_n$ succeeds and $B_{\alpha_n}$ otherwise. Its channel on a program $z$ is $d_n(z)\id_A+(1-d_n(z))B_{\alpha_n}$. This equals $D_\omega$ exactly on $p^{\otimes n}$ and tends to $\id_A$ on $q^{\otimes n}$. Use Lemma~\ref{lem:program} at the pure program $p^{\otimes n}$. On the additional output of $H_n$, the effect $a$ still reads the label $i$ perfectly for input $x_i$ at that program. Each wrong-answer probability is a physical effect on the program vanishing at $p^{\otimes n}$. It therefore vanishes also at $q^{\otimes n}$. Only the control input is changed in this argument. In particular the channel $H_n$ chosen using $p^{\otimes n}$ is held fixed for the test on $q^{\otimes n}$.

At program $q^{\otimes n}$, reading $a$ on the additional output refines the first-output channel $M_n\to\id_A$. The outcome-one maps $K_n$ satisfy $u_A K_n(x_0)=0$ and $u_A K_n(x_1)=1$. Since $0\le u_AK_n\le u_A$, the interval in the finite-dimensional dual is compact and supplies a limit point. Its two values remain zero and one, contradicting Lemma~\ref{lem:norecord}. Hence every $q\ne p$ is detected by some physical effect vanishing at $p$. Choose a finite basis of the span of these effects from among them and average the chosen effects. Nonnegativity gives the stated common zero set. For a one-state system use the zero effect directly.

If a two-dimensional face of a state cone had normalized endpoints $p,q$, take a pure purification $\Psi$ of their midpoint. Every conditional state on the first side lies in that face, so local tomography gives $\Psi=p\otimes y+q\otimes z$. An effect vanishing at $q$ and positive at $p$ implies $y\ge0$, and exchanging the roles gives $z\ge0$. Both have normalization $1/2$, contradicting purity. A nontrivial finite polytope has an edge, with the segment itself allowed in dimension one. The cone over that edge is a two-dimensional face, so a nontrivial system cannot have just finitely many pure states.
\end{proof}

\subsection{Two opposite changes from a sequence of programs}\label{sec:secants}

The next step uses no differentiable selection of purifications, programs or recovery channels. The center of the two differences moves along the sequence. This is necessary because the limit of the pure programs is allowed to be mixed.

\begin{lemma}[Opposite secants]\label{lem:secants}
In a system $D$ with infinitely many pure states there exist pure $p_n,z_n^+,z_n^-$, numbers $s_n^\pm>0$ tending to zero, and a nonzero $v\in\ker u_D$ such that
\begin{equation}\label{eq:secants}
 (z_n^\pm-p_n)/s_n^\pm \longrightarrow \pm v .
\end{equation}
\end{lemma}
\begin{proof}
Choose a sequence of distinct pure states $w_n$ converging to $w$, omitting $w$ itself. For an arbitrary Euclidean norm let $r_n=\|w_n-w\|$. Pass to a subsequence with $(w_n-w)/r_n\to v$ of norm one, and thin it further so that $r_{n+1}/r_n\to0$. For $n\ge2$ take
\[
 p_n=w_n,\quad z_n^+=w_{n-1},\quad z_n^-=w_{n+1},
 \qquad s_n^+=r_{n-1},\quad s_n^-=r_n .
\]
Substitution gives \eqref{eq:secants}. All three programs are pure regardless of $w$.
\end{proof}

\begin{proposition}[Generators for every effect]\label{prop:generators}
For every physical effect $a$ on any system $A$, there is a real linear $X_a$ on $V_A$ satisfying
\begin{equation}\label{eq:generators}
 u_AX_a=a,\qquad \exp(t X_a)\in\Fil_A\quad(t\in\R).
\end{equation}
\end{proposition}
\begin{proof}
Choose one nontrivial $D$ and the programs from Theorem~\ref{thm:exposure} and Lemma~\ref{lem:secants}. Choose a physical binary effect $f$ on $D$ with $f(v)\ne0$. Let $Z$ carry distinguishable states for the two values of a bit and let $b$ read the value one.

On $D A$ measure $f$ and $a$, with outcomes $i,j\in\{0,1\}$. Prepare the one-flag with probability $\tfrac12[1+(i-f(p_n))j]$ and the zero-flag otherwise. This is in $[0,1]$ and gives a channel $N_n:DA\to Z$ satisfying, for normalized programs $z$,
\begin{equation}\label{eq:signal}
 b N_n(z\otimes x)=\tfrac12 u_A(x)+\tfrac12(f(z)-f(p_n))a(x).
\end{equation}
At $p_n$ the entire output is the fixed equal flag mixture. Apply Lemma~\ref{lem:program} to get $H_n:DA\to ZA$. Define a linear map $V_D\to\operatorname{End}(V_A)$ by
\[
 T_n(z)x=2(b\otimes\id_A)H_n(z\otimes x).
\]
Then $T_n(p_n)=\id_A$, $T_n(z)\in\Pos(A,A)$ for normalized $z$, and
\begin{equation}\label{eq:response}
 u_AT_n(z)=u_A+(f(z)-f(p_n))a \qquad(z\in\Omega_D).
\end{equation}
The $T_n$ are uniformly bounded as linear maps. Indeed choose bases of normalized states on $D$ and $A$. On all pairs of basis elements the output lies in the compact set of positive elements of normalization at most two. The large and possibly varying recovery systems no longer appear. Pass to a single subsequence $T_n\to T$.

Write $h_n^\pm=(z_n^\pm-p_n)/s_n^\pm$. On the same subsequence for both signs,
\[
 \left\|\frac{T_n(z_n^\pm)-\id_A}{s_n^\pm}-T(\pm v)\right\|
 \le \|T_n\|\,\|h_n^\pm\mp v\|+\|T_n-T\|\,\|v\|.
\]
Indeed $T_n(p_n)=\id_A$ exactly, so the quotient on the left before subtraction equals $T_n(h_n^\pm)$. No term $\|T_n-T\|/s_n^\pm$ occurs. By \eqref{eq:secants} and the difference of the two instances of \eqref{eq:response} at $z_n^\pm$ and $p_n$,
\[
 \frac{T_n(z_n^\pm)-\id_A}{s_n^\pm}\longrightarrow \pm Y,
 \qquad Y=T(v),\qquad u_A Y=f(v)a .
\]
For $t>0$, taking the powers $\lfloor t/s_n^\pm\rfloor$ of $T_n(z_n^\pm)$ gives limits $e^{\pm tY}$, by the expansion of the matrix logarithm at the identity. The remainder in $\log(I+s_n^\pm(\pm Y+o(1)))$ after the linear term is $O((s_n^\pm)^2)$ in a fixed matrix norm, so it vanishes after multiplication by the number of steps. Both limits belong to $\Pos(A,A)$ by sequential composition and Proposition~\ref{prop:closed}. They are inverse to one another. Rescale by $f(v)$ to obtain $X_a=Y/f(v)$, proving \eqref{eq:generators}.
\end{proof}

\begin{theorem}[Physical homogeneity without a fixed purifying system]\label{thm:homogeneous}
Under $\LT+\Pbase$, every $\Fil_A$ acts transitively on $\intt C_A$. Moreover $E_A=C_A^*$ as cones, and every finite family of positive functionals summing to $u_A$ is a physical measurement.
\end{theorem}
\begin{proof}
Choose physical effects $a_1,\ldots,a_d$ forming a basis of $V_A^*$ and their generators from Proposition~\ref{prop:generators}. At the origin the derivative of
\[
 (t_1,\ldots,t_d)\longmapsto
 u_A e^{t_1X_{a_1}}\cdots e^{t_dX_{a_d}}
\]
has columns $a_i$. The inverse function theorem supplies a neighborhood of $u_A$ in its pullback orbit. Translation by any $g^*$ in the group gives a neighborhood of $g^*u_A$ in the same orbit, proving openness in $\intt C_A^*$. It is also relatively closed. If $g_n^*u_A$ converges to an internal functional, then for some constants $c,C>0$,
$c u_A\le g_n^*u_A\le C u_A$ for all sufficiently large $n$. Applying $(g_n^{-1})^*$ gives $C^{-1} u_A\le(g_n^{-1})^*u_A\le c^{-1}u_A$. For the norm with unit ball $[-u_A,u_A]$, positivity gives $\|g_n^*\|\le C$ and $\|(g_n^{-1})^*\|\le 1/c$. Pass to a common subsequence on which $g_n\to g$ and $g_n^{-1}\to h$. Continuity gives $gh=hg=\id$, and Proposition~\ref{prop:closed} puts both limits in $\Pos(A,A)$. Hence $g\in\Fil_A$ and the limiting functional is $g^*u_A$. The orbit is nonempty, open and relatively closed in a convex open set, so it fills the dual interior. Apply Lemma~\ref{lem:dualtrans} and Proposition~\ref{prop:dual}.
\end{proof}

\paragraph{Dependence on the hypotheses.}
Purification with a state-dependent auxiliary enters in forming the faithful references and the dilation onto a face. Comparison at boundary marginals is used when extracting the recovery at a pure program. No step requires a pure bipartite state with \emph{both} marginals internal. In Lemma~\ref{lem:norecord} the dominating pure state is fixed. In Lemma~\ref{lem:secants} the limiting program may be mixed. Proposition~\ref{prop:generators} takes limits only after all variable registers have been eliminated. It derives transitivity by varying the program on a single system, using its ordinary compact state space. Each exponential in \eqref{eq:generators} is a filter and can require postselection. The exponential need not preserve normalization.

\section{Classification by a homogeneous tensor square}\label{sec:square}

We now work with nonzero cones alone. All cones in this section are convex, closed, pointed and generating in finite-dimensional real spaces. We call a cone homogeneous when its linear automorphisms act transitively on its interior. A tensor cone $K\subset V\otimes V$ is intermediate for $C\subset V$ if
\begin{equation}\label{eq:sandwich}
 x\otimes y\in K,\qquad f\otimes h\in K^*
 \qquad(x,y\in C,\ f,h\in C^*).
\end{equation}
Neither inclusion prescribes which entangled elements the cone contains. Put $H_s=\mathrm{Herm}_s(\C)_+$.

\begin{theorem}[Classification from one tensor square]\label{thm:square}
Let $C$ admit an intermediate homogeneous tensor square $K$ invariant under interchange of the factors. Suppose a subgroup $G\subseteq\Aut(C)$ acts transitively on $\intt C$ and
\begin{equation}\label{eq:lift}
 (g\otimes\id)K=K\qquad(g\in G).
\end{equation}
Then, for positive integers $s_\alpha$,
\[
 C\simeq\bigoplus_\alpha H_{s_\alpha},
 \qquad K\simeq\bigoplus_{\alpha,\beta}H_{s_\alpha s_\beta}.
\]
Conversely these local cones admit such squares. The isomorphisms here concern ordered vector spaces. No fixed identification of $K$ with the usual positive matrix cone in the input coordinates is asserted. Compatibility of a whole theory's tensor products is addressed in Section~\ref{sec:completion}.
\end{theorem}

The proof works even when $G$ is a proper subgroup of $\Aut(C)$. The change of local coordinates is the same on both copies of $C$. A separate choice of coordinates is made on $K$. The first lets us use a particular scaling without assuming it is physically available. The second identifies exactly which blocks of $K$ can contain a given product of local coordinates.

\subsection{Block coordinates and diagonalization}

We recall the matrix realization of Ishi \cite{ishimatrix,chua}. In suitable linear coordinates a homogeneous cone is $\mathcal V\cap\mathbb S_+^N$. Its diagonal blocks are $x_i I_{n_i}$, $1\le i\le r$, and its upper off-diagonal blocks lie in independent real linear spaces $\mathcal V_{ij}$, with the lower blocks given by transpose. The index count $r$ is the homogeneous rank. With $\mathcal V_{ii}=\R I_{n_i}$ the relevant identities are
\begin{equation}\label{eq:ishi}
 \mathcal V_{ij}\mathcal V_{jk}\subseteq\mathcal V_{ik},\qquad
 \mathcal V_{ij}^{\mathsf T}\mathcal V_{ik}\subseteq\mathcal V_{jk},
 \qquad A^{\mathsf T}A=|A|^2 I_{n_j}\quad(A\in\mathcal V_{ij}).
\end{equation}
Here the first inclusion holds for $i\le j\le k$ and the second for $i\le j<k$. The last identity uses $i\le j$ and $|A|^2=\Tr(A^{\mathsf T}A)/n_j$. In particular $|AB|=|A||B|$ for composable blocks. Writing $m_{ij}=\dim\mathcal V_{ij}$ and extending this notation symmetrically for distinct indices, we have
\begin{equation}\label{eq:monotone}
 i<j<k,\quad m_{ij}m_{jk}>0
 \quad\Longrightarrow\quad m_{ik}\ge\max(m_{ij},m_{jk}).
\end{equation}
Indeed multiplication by a fixed nonzero block is injective on the other space.

Write $e_i$ for a diagonal block unit and $f_i$ for its coordinate functional. The face on indices $i,j$ is the cone
\begin{equation}\label{eq:lorentz}
 (a,b,x),\qquad a,b\ge0,\quad |x|^2\le ab,\qquad x\in\mathcal V_{ij}.
\end{equation}
This follows from the two-block Schur complement, including the boundary by continuity. Compression onto these indices is positive. More generally each principal set of indices defines a face, since a zero diagonal block of a positive matrix forces its entire block row and column to vanish. The two-index face is the minimal face of $e_i+e_j$.

The allowed block upper triangular matrices form a unital algebra $\mathcal T$. Those with positive scalar diagonal blocks form a group $\mathcal T_+$. Its congruences $\rho(T)X=T^{\mathsf T}XT$ preserve the cone and act transitively on the interior by block Cholesky factorization \cite[Thm.~2.1 and Sec.~2.1]{chua}. For the passage from the open cone in that theorem to its closure, note that $X+\epsilon I$ is positive definite for each positive semidefinite $X\in\mathcal V$ and $\epsilon>0$. The identity lies in $\mathcal V$. In the upper triangular convention $\rho(TU)=\rho(U)\rho(T)$. We use this statement for $K$ as well as $C$. To see explicitly why the Cholesky step respects the prescribed spaces, factor the first diagonal pivot $aI$ of a positive definite element with first block row $(aI,X_{12},\ldots)$. The remaining Schur complement has blocks $X_{jk}-a^{-1}X_{1j}^{\mathsf T}X_{1k}$ for $1<j\le k$. These are allowed by \eqref{eq:ishi}, including scalar diagonal blocks. Iteration gives $T^{\mathsf T}T$. Conversely $\rho(T)$ sends $U^{\mathsf T}U$ to $(UT)^{\mathsf T}(UT)$, and triangular inversion stays in the algebra by the finite nilpotent expansion after diagonal scaling. An interior stabilizer in any proper cone is compact. Indeed it preserves the order interval $[-e,e]$ of its fixed interior point $e$, a bounded symmetric neighborhood of zero. The group and its inverses are therefore bounded, and limits remain automorphisms.

\begin{lemma}[Diagonalizing a positive-spectrum automorphism]\label{lem:diagonalize}
If $S$ is an automorphism of a homogeneous cone, diagonalizable over $\R$ with strictly positive eigenvalues, one can choose Ishi coordinates in which
\[
 SX=D X D,\qquad D=\operatorname{diag}(d_a I_{n_a}),\quad d_a>0.
\]
In particular the eigenvalue on block $ab$ is the geometric mean of those on the two diagonal rays.
\end{lemma}
\begin{proof}
Start in any Ishi coordinates. The congruences $\rho(T)$, $T\in\mathcal T_+$, preserve a common complete flag $\mathcal F$ of the real space $\mathcal V$. A complete flag is a nested chain of subspaces, one of each dimension. Indeed the output block $ij$ is a sum of $T_{pi}^{\mathsf T} X_{pq}T_{qj}$ with $p\le i$, $q\le j$. The only term with $p+q=i+j$ is a scalar multiple of the input block $ij$. With increasing index sum the output depends only on earlier coordinates and the coordinate itself. The matrices are lower triangular, so the spans of the \emph{last} $k$ basis vectors give the invariant flag. The order within a tied index sum is immaterial.

Let $J$ be the stabilizer of the identity matrix in the full cone automorphism group. Transitivity of the triangular group gives $\Aut(C)=J\rho(\mathcal T_+)$, since for each $h\in\Aut(C)$ one can choose $T$ with $\rho(T)^{-1}I=h^{-1}I$. Then $h\rho(T)^{-1}\in J$. Thus the orbit of $\mathcal F$ is compact. The flags $S^n\mathcal F$ converge to an $S$-invariant flag. To see this for a $k$-plane, represent it by the line of a nonzero exterior product of a basis. Under $(\bigwedge^k S)^n$ the component of largest eigenvalue present dominates, including when that eigenspace has dimension greater than one. The line represents a plane because decomposable projective exterior products form a closed set. Inclusions of successive planes are also closed, and each limiting plane is invariant since its exterior line is invariant. Compactness now puts the limit flag in the same orbit. Writing the limiting flag as $j_0\mathcal F$ with $j_0\in J$, we replace $S$ by $j_0^{-1}Sj_0$. Thus we may assume it preserves $\mathcal F$. The conjugation takes place on the real space of allowed symmetric blocks. At this point $j_0$ need not be a congruence on the ambient matrix space.

In this basis $S$ is triangular with positive diagonal. In the factorization $S=j\rho(T)$, $j$ is also triangular with positive diagonal. A matrix of this kind with all integer powers bounded is the identity, since its diagonal is one and a nontrivial unipotent part would have unbounded powers. Thus $S=\rho(T)$.

For clarity we remove possible repeated-eigenvalue issues in passing from the congruence to $T$. Write $T=T_sT_u$ with commuting semisimple and unipotent factors. Both lie in $\mathcal T_+$, since $T_s$ is the sum of the eigenvalues times their generalized spectral projectors, which are polynomials in $T$, and $T_u=T_s^{-1}T$. On the space of symmetric matrices $\rho(T_s)$ is diagonalizable and $\rho(T_u)$ is unipotent. The same holds on their invariant subspace $\mathcal V$. On each eigenspace of $\rho(T_s)$ in $\mathcal V$, the restriction of $S$ is diagonalizable and equals a nonzero scalar times the restriction of $\rho(T_u)$. The latter restriction is therefore both diagonalizable and unipotent, hence the identity. This argument includes repeated eigenvalues. Applying it to $I$ makes $T_u$ orthogonal and hence trivial.

Finally let $P_\lambda$ be the spectral projectors of $T$ and $E_\lambda$ the diagonal selectors for blocks with diagonal value $\lambda$. Then $U=\sum_\lambda P_\lambda E_\lambda$ belongs to $\mathcal T_+$ with identity diagonal, and $TU=UD$ for $D=\sum_\lambda\lambda E_\lambda$. Thus $\rho(U)\rho(T)\rho(U)^{-1}=\rho(D)$, with the order reversed as required for congruences.
\end{proof}

\begin{lemma}[A scaling compatible with the square]\label{lem:transport}
Fix Ishi coordinates on $C$ and a positive block diagonal congruence $d$ on $C$ with scalar blocks. Under the hypotheses of Theorem~\ref{thm:square}, there is a $k\in\Aut(C)$ such that $K'=(k\otimes k)K$ is invariant under both $d\otimes\id$ and $\id\otimes d$.
\end{lemma}
\begin{proof}
For $n\ge1$ write $d^n=k_n g_n$, with $g_n\in G$ and $k_n$ in the compact stabilizer of an interior point $e$. Indeed transitivity gives $g_n^{-1}e=d^{-n}e$, so $k_n=d^n g_n^{-1}$ fixes $e$. No closedness of $G$ is needed. Thus
\[
 K_n=(d^n\otimes\id)K=(k_n\otimes\id)K.
\]
Pass to $k_{n_j}\to k$ and put $L=(k\otimes\id)K$. Every $z\in\intt L$ belongs to $K_{n_j}$ for all sufficiently large $j$, by continuity of the inverses. For a fixed $z$, membership in $K_n$ is eventually constant along the \emph{whole} sequence. Indeed $K$ has a linear positive-semidefinite representation. Each principal minor testing $(d^{-n}\otimes\id)z\in K$ is a finite sum $\sum_\ell c_\ell b_\ell^n$ with $b_\ell>0$. After collecting equal bases, its sign stabilizes by the largest surviving base, or the sum vanishes identically. There are only finitely many minors. More explicitly, if $\iota$ is the linear matrix realization of $K$, then $\iota((d^{-n}\otimes\id)z)=\sum_{\lambda}\lambda^{-n} A_{\lambda}(z)$, using the spectral projections of $d$ with $\lambda>0$. The determinant expansion therefore has the asserted form even at repeated eigenvalues. The stabilization index can depend on $z$. In particular, the argument makes no assertion about convergence of the automorphisms $g_n$ or simultaneous stabilization on the boundary.

For each fixed $z\in\intt L$, infinitely many memberships imply membership for every sufficiently large integer $n$. In particular $z\in K_{n_j-1}\cap K_{n_j+1}$ for large $j$. This inference would fail for subsequential convergence alone. Hence $(d^{\pm1}\otimes\id)z\in K_{n_j}$ and applying $k_{n_j}^{-1}\otimes\id$ and using closedness of $K$ gives $(d^{\pm1}\otimes\id)z\in L$. Taking closures proves $(d\otimes\id)L=L$. Applying $\id\otimes k$, which commutes with this action, proves the first assertion for $K'$. The swap proves the second. Indeed the swap commutes with $k\otimes k$, so it acts on $K'$ even if $k\otimes\id$ did not preserve $K$. This changes coordinates on both factors by the same map and preserves \eqref{eq:sandwich}.
\end{proof}

\subsection{The product frame and the two opposite pairs}\label{sec:crossing}

Choose $d$ in Lemma~\ref{lem:transport} with diagonal matrix blocks $2^{p_i}I_{n_i}$ where $p_i=3^{i-1}$. Set $q_j=3^r p_j$. In the new coordinates, again writing $K$ for $K'$, the operator
\[
 S=d\otimes d^{\,3^r}
\]
preserves $K$. Its eigenvalues on products of local blocks $ij$ and $kl$, allowing diagonal blocks, are
\begin{equation}\label{eq:digits}
 2^{p_i+p_j+q_k+q_l}.
\end{equation}
Uniqueness of the base-three digits distinguishes both unordered pairs, including repetitions. The first $r$ digits count the occurrences of $i,j$ and the next $r$ count $k,l$, with no carries. This choice makes coincidences of eigenvalues inside a tensor product block explicit.

\begin{lemma}[Product coordinates of the composite]\label{lem:frame}
In Ishi coordinates on $K$ diagonalizing $S$, the diagonal units may be taken to be precisely $e_i\otimes e_k$. In particular $r(K)=r(C)^2$. Label these units by $(i,k)$ and denote the upper block between two different labels $a,b$ by $W_{a,b}$, using the actual Ishi order to orient it. For $i<j$ and $k<l$, with the dimension formulas extended by symmetry,
\begin{align}
 \dim W_{(i,k),(j,k)}&=m_{ij},&
 \dim W_{(i,k),(i,l)}&=m_{kl},\label{eq:edges}\\
 \mathcal V_{ij}\otimes\mathcal V_{kl}
 &\ \simeq\ W_{(i,k),(j,l)}\oplus W_{(i,l),(j,k)}. \label{eq:rectangle}
\end{align}
The last isomorphism is the restriction of the linear change to composite block coordinates.
\end{lemma}
\begin{proof}
Use Lemma~\ref{lem:diagonalize}. The functional $f=\sum_i f_i$ is strictly positive on $C\setminus\{0\}$. Also $f\otimes f$ is strictly positive on $K\setminus\{0\}$. Indeed each $a,b\in C^*$ is dominated by some multiple of $f$, so \eqref{eq:sandwich} shows that vanishing of $f\otimes f$ on $z\in K$ makes every $a\otimes b$ vanish there. Such products span the dual space.

Every diagonal unit of $K$ is a positive eigenvector. All eigenspaces in \eqref{eq:digits} except the diagonal times diagonal ones are annihilated by $f\otimes f$. Each remaining eigenspace is a single line $\R(e_i\otimes e_k)$. Every one of these lines must occur, since the sum of the composite diagonal units is interior and each nonzero positive $f_i\otimes f_k$ must be positive there. Rescale the composite units by a diagonal congruence commuting with $S$ to identify them exactly with the products. Indeed linear independence forbids duplicate diagonal rays. Since $e_i\otimes e_k\in K$ and $K$ is pointed, the scaling on each ray is positive. The diagonal coordinate functional and $f_i\otimes f_k$ agree on this line and vanish on every other eigenspace, so they coincide.

The eigenvalue on the block between $(i,k)$ and $(j,l)$ is the geometric mean of the corresponding diagonal eigenvalues. As a check on degeneracies, a product of two diagonal labels has two even digit counts, one per factor. An off-diagonal block has at least one factor with two distinct occupied digits, so it cannot enter such a diagonal line. The geometric mean gives \eqref{eq:digits}, so a pair differing in one index has just one possible block. Here each unordered local pair is read in increasing order. Reversing a pair in the composite order transposes the displayed block but does not change its dimension. Norms below always use the upper block in its own Ishi order. A pair differing in both indices shares its eigenvalue with precisely the other opposite pair in that rectangle. This proves the assertions, also when a block has dimension zero.
\end{proof}

\begin{lemma}[Equal dimensions for the opposite pairs]\label{lem:balance}
For each rectangle in \eqref{eq:rectangle},
\begin{equation}\label{eq:balance}
 \dim W_{(i,k),(j,l)}=\dim W_{(i,l),(j,k)}=\tfrac12 m_{ij}m_{kl}.
\end{equation}
\end{lemma}
\begin{proof}
Write $U=\mathcal V_{ij}$, $V'=\mathcal V_{kl}$, and $W_1,W_2$ for the two target spaces. Use the block norms from \eqref{eq:ishi} and the real Hilbert tensor norm on $U\otimes V'$. Let
\[
 B=(B_1,B_2):U\otimes V'\longrightarrow W_1\oplus W_2
\]
be the isomorphism in \eqref{eq:rectangle}. If either input space has dimension zero, \eqref{eq:rectangle} makes both output spaces zero. In the remaining case we allow either output space to be zero until saturation rules this out. For unit $x\in U$, $y\in V'$, put $w=x\otimes y$. The local elements $(1,1,x)$ and $(1,1,y)$ supported on the indicated indices are positive by \eqref{eq:lorentz}. Their product has diagonal entries one at all four corners. Terms with only one off-diagonal input have a different eigenvalue by \eqref{eq:digits}. Thus the opposite blocks of this product are exactly $B_1w,B_2w$. Compression onto either opposite pair in $K$ gives
\begin{equation}\label{eq:primalnorm}
 |B_a w|\le 1\qquad(a=1,2).
\end{equation}

Use also the local functionals supported on the two principal faces, given there by
\[
 (s,t,z)\longmapsto s+t+2\langle x,z\rangle
\]
and the corresponding formula for $y$. They are positive on the entire local cone by principal compression and $s+t\ge2\sqrt{st}$. Their product is positive on $K$ by \eqref{eq:sandwich}. It has diagonal coefficients one at the corners and restricts to the local tensor block as $4\langle w,\cdot\rangle$. In the $W_1\oplus W_2$ coordinates the same restriction has the form $2\langle Rw,\cdot\rangle$, where
\begin{equation}\label{eq:R}
 R=(R_1,R_2)=2(B^{-1})^*.
\end{equation}
Here the star denotes the Euclidean adjoint for the specified block norms. On the face of pair $a$ the dual product evaluates at $(1,1,z)$ as $2+2\langle R_aw,z\rangle$. For $|z|\le1$ this must be nonnegative. Taking $z=-R_aw/|R_aw|$ when $R_aw\ne0$ gives $|R_aw|\le1$, also true for a zero block. The coefficient two in \eqref{eq:R} comes from the identity $2\langle Rw,Bv\rangle=4\langle w,v\rangle$ for \emph{every} $v$ in the tensor block.

There is a short trace argument that avoids any assumption of invertibility for a component $B_a$. Put $N=m_{ij}m_{kl}$ and choose an orthonormal basis $(w_\nu)_{\nu=1}^N$ of simple tensors by tensoring orthonormal bases of the two factors. Since $BR^*=2I$ on the direct sum, compression to the $a$th summand gives $B_aR_a^*=2I_{W_a}$. Hence
\begin{equation}\label{eq:saturation}
 2\dim W_a=\Tr(R_a^*B_a)
 =\sum_{\nu=1}^{N}\langle R_aw_\nu,B_aw_\nu\rangle\le N .
\end{equation}
The two dimensions sum to $N$ by \eqref{eq:rectangle}, forcing equality twice. This also excludes a missing opposite block when $N>0$. The separate norm estimates were applied only to simple unit tensors.
\end{proof}

\begin{figure}[ht]
\centering
\begin{minipage}[c]{.46\linewidth}
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \coordinate (A) at (0,2.22);
 \coordinate (B) at (3.72,2.22);
 \coordinate (C) at (0,0);
 \coordinate (D) at (3.72,0);
 \draw[line width=.95pt,blue!42!black] (A) -- node[above] {$m$} (B)
    -- node[right] {$m$} (D) -- node[below] {$m$} (C) -- node[left] {$m$} (A);
 \draw[line width=1pt,teal!85!black] (A) -- node[pos=.255,fill=white,inner sep=1.4pt,text=teal!70!black] {$m^2/2$} (D);
 \draw[line width=1pt,densely dashed,orange!72!black] (B) -- node[pos=.255,fill=white,inner sep=1.4pt,text=orange!62!black] {$m^2/2$} (C);
 \foreach \p in {A,B,C,D}{\fill[blue!42!black] (\p) circle(1.65pt);}
 \node[above left,inner sep=2pt] at (A) {$(i,i)$};
 \node[above right,inner sep=2pt] at (B) {$(i,j)$};
 \node[below left,inner sep=2pt] at (C) {$(j,i)$};
 \node[below right,inner sep=2pt] at (D) {$(j,j)$};
\end{tikzpicture}
\end{minipage}\hfill
\begin{minipage}[c]{.5\linewidth}
\small
\textbf{How the four corners constrain $m$}\\[.45em]
Each corner is a diagonal unit of the composite cone. Each segment labels a real block dimension. The two diagonals together carry the $m^2$ coordinates of the tensor product of the two local off-diagonal spaces. Neither diagonal is privileged by the choice of block order.
\end{minipage}
\caption{The same pair of local indices on two copies. The drawing specifies incidence only. The linear order of these four indices in the composite representation is arbitrary.}
\label{fig:square}
\end{figure}

\begin{proposition}[Selection of two real off-diagonal coordinates]\label{prop:two}
Every nonzero $\mathcal V_{ij}$ has dimension two.
\end{proposition}
\begin{proof}
Use the same pair $i,j$ in both factors as in Figure~\ref{fig:square}. For $m=m_{ij}>0$ the four sides of the resulting square have block dimension $m$ and both diagonals have dimension $m^2/2$. In particular $m$ is even. List its four corners in the Ishi order of $K$. Take the first corner and its opposite. If the opposite is not last, take any later corner. In this ordered triple the first edge is a diagonal and the outer edge is a side. If the opposite is last, the two middle corners are opposite. Use the first three corners, for which the second edge is a diagonal and the outer edge is a side. In either case \eqref{eq:monotone} gives
\[
 \frac{m^2}{2}\le m .
\]
These two cases exhaust the orders, since the opposite of the first corner occupies position two, three or four. The only positive even possibility is $m=2$.
\end{proof}

For comparison, a real two-level matrix cone would require a block of dimension $1/2$ in its square. A quaternionic one would require two blocks of dimension eight, while the ordered triple bounds one of them by four. For the complex two-level cone, writing the two coordinates as complex numbers, the map $z\otimes w\mapsto(zw,z\overline w)$ realizes the two norm equalities above.

\subsection{Missing blocks and the complex matrix structure}

For a cone without two-dimensional simplicial faces every local block is nonzero, so Proposition~\ref{prop:two} already fixes all its block dimensions. We include the argument with missing blocks to identify exactly what the square alone forces.

\begin{lemma}[Connected components are complete]\label{lem:cliques}
Join $i$ to $j$ when $m_{ij}>0$. Every connected component of this graph is complete.
\end{lemma}
\begin{proof}
We first record a fact about the frame of $K$. Suppose the swap interchanges two diagonal units $e_a,e_b$ with $W_{a,b}\ne0$, where here $e_a$ denotes a composite unit. There is an automorphism sending $e_a$ to a positive multiple of $e_b$ and fixing every other diagonal unit except possibly $e_b$. To see this, order $a<b$. The congruences by $I+T_{ab}$, with just the indicated upper block added, fix all diagonal units except $e_a$. On the two-index face they take $e_a$ to $(1,|T_{ab}|^2,T_{ab})$, exhausting the extreme rays except $e_b$ up to scale. Conjugate this family by the swap, which permutes the entire frame and preserves this face. The conjugate family moves $e_b$ to every extreme ray there except $e_a$ and fixes the other units. Choose a third extreme ray, which exists because $W_{a,b}\ne0$. If $h_a,h_b$ take the respective starting rays to it, then $h_b^{-1}h_a$ takes the ray of $e_a$ to that of $e_b$ and fixes each other frame unit outside the pair. The swap need not fix any of those units individually, since it occurs together with its inverse. Reversing this construction handles the other order. In particular, for $c$ distinct from both, the faces of $e_a+e_c$ and $e_b+e_c$ have equal dimension.

If distinct $i,j,k$ satisfied $m_{ij}m_{jk}>0$ but $m_{ik}=0$, take $a=(i,j)$, $b=(j,i)$ and $c=(k,j)$. The swap interchanges $a,b$, and their block is nonzero by \eqref{eq:balance}. Yet \eqref{eq:edges} gives $\dim W_{a,c}=0$, whereas \eqref{eq:balance} gives $\dim W_{b,c}=m_{jk}m_{ij}/2>0$. The minimal face for a pair $v,w$ has dimension $2+\dim W_{v,w}$ by \eqref{eq:lorentz}, unchanged under positive rescaling of either ray. This contradicts equality of the two face dimensions. Adjacency together with equality is therefore transitive.
\end{proof}

\begin{lemma}[Complex coordinates]\label{lem:complex}
An Ishi cone on $s$ indices with every off-diagonal block of real dimension two is order-isomorphic to $H_s$.
\end{lemma}
\begin{proof}
The cases $s=1,2$ follow directly from the diagonal and \eqref{eq:lorentz}. For $s\ge3$, choose unit blocks $E_{i,i+1}$ and put $E_{ij}=E_{i,i+1}\cdots E_{j-1,j}$. Choose a perpendicular unit $F_{12}$. Recursively choose the unique $F_{j,j+1}$ satisfying
\[
 E_{j-1,j}F_{j,j+1}=F_{j-1,j}E_{j,j+1}.
\]
Multiplication by a unit block on either side is a linear isometry onto the target two-dimensional space, so these are perpendicular units. Define $F_{ij}$ by replacing any one factor in $E_{ij}$ by its $F$. The recursion and associativity make the result independent of position. For every $i<j<k$,
\[
 E_{ij}F_{jk}=F_{ij}E_{jk}=F_{ik},\qquad F_{ij}F_{jk}=-E_{ik}.
\]
Indeed the last product is a unit perpendicular to $F_{ik}$, and the plus sign would give $(E_{ij}+F_{ij})(E_{jk}+F_{jk})$ norm $\sqrt8$ instead of $2$. Mapping $(E_{ij},F_{ij})$ to $(1,\mathrm i)$ gives complex multiplication. More explicitly, for adjacent factors a single $F$ can move by one slot by the defining recursion. Prefix and suffix multiplication by the other $E$'s preserves the equality and the norm. This establishes compatibility for all overlapping triples without separate choices of phase for different paths.

For $i<j<k$ and $A\in\mathcal V_{ij}$, $B\in\mathcal V_{ik}$, $Z\in\mathcal V_{jk}$ the trace normalization gives
$\langle A^{\mathsf T}B,Z\rangle_{jk}=\langle B,AZ\rangle_{ik}$.
Both inner products use the same divisor $n_k$ because both blocks in each pairing have column size $n_k$. Under the chosen real isometries with $\C$, the adjoint of multiplication by $a$ is multiplication by $\bar a$. Thus $A^{\mathsf T}B$ represents $\overline a b$, with the equal-column case $A^{\mathsf T}A$ given by \eqref{eq:ishi}. Keeping the scalar diagonal and filling the lower triangle by complex conjugation now sends $T^{\mathsf T}T$ to the ordinary complex Cholesky product $t^*t$. The upper triangular parameters with positive diagonal range freely on both sides, so the interiors correspond bijectively. Taking closures proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:square}]
Proposition~\ref{prop:two} and Lemma~\ref{lem:cliques} decompose the local matrix realization into complete components of sizes $s_\alpha$, with no entries between them. Apply Lemma~\ref{lem:complex} on each component. Equations~\eqref{eq:edges} and \eqref{eq:balance} show that the composite components are the Cartesian products of the local components, again with every nonzero off-diagonal block of dimension two. The same lemma applies. Conversely, the usual complex tensor products on pairs of summands give an intermediate homogeneous square with swap, and independent invertible complex congruences on the local summands give the required transitive group.
\end{proof}

\paragraph{Check on the scope of Theorem~\ref{thm:square}.}
Let $C=H_2$ and, in the usual product coordinates, set $K=(\id\otimes\tau)H_4$ with $\tau$ matrix transpose. This cone is homogeneous by linear isomorphism. The transpose preserves the local positive cone and is self-adjoint for the trace pairing, so both product inclusions hold. Invertible congruences on the first factor commute with the second transpose. Swap invariance follows because the two partial transposes differ by total transpose, which preserves $H_4$. Yet the partial transpose of the projector onto $(|00\rangle+|11\rangle)/\sqrt{2}$ is half the swap operator and has eigenvalue $-1/2$ on the antisymmetric line. Thus $K\ne H_4$ in these coordinates. This is precisely why the orientation step below is needed.

\section{Completing the operational reconstruction}\label{sec:completion}

\begin{lemma}[No simplicial mixed face]\label{lem:nosimplex}
Under $\LT+\Pbase$ and $E_B=C_B^*$ for every $B$, no state cone has a simplicial face of dimension greater than one.
\end{lemma}
\begin{proof}
Suppose a simplicial face $F$ is generated by linearly independent normalized pure states $p_1,\dots,p_k$, with $k\geq2$. Choose $\rho=\sum_i t_i p_i$ with all $t_i>0$ and $\sum_i t_i=1$. Choose an exact purification $\Psi_{AB}$ of this specific $\rho$ by $\Pbase$. All conditional states on $A$ given effects on $B$ lie in $F$ because each physical effect is bounded by $u_B$ and $F$ is a face. The effects span the dual space, so local tomography gives $\Psi=\sum_i p_i\otimes y_i$ with $y_i\in V_B$. For any positive physical effect $b$ the coefficients $b(y_i)$ are nonnegative by the simplicial representation. Since $E_B=C_B^*$, duality implies $y_i\in C_B$. Also $u_B(y_i)=t_i>0$. Thus $\Psi$ is a nontrivial convex mixture of distinct normalized product states, contradicting purity. A vanishing block space $\mathcal V_{ij}$ would give a two-block principal face isomorphic to $\R_+^2$, also a face of the original state cone. This is impossible.
\end{proof}
In particular a nontrivial direct sum is impossible, since a ray from each of two summands gives such a face. This argument concerns purification of a boundary state when the two-ray face is proper. 

\subsection{Choosing complex coordinates consistently}\label{sec:orientation}

This step implements the product representation of Nakahira \cite[Lemmas~44 and~70, Appendix~J]{nakahira}. For the two-factor form, Nakahira applies a linear preserver theorem of Xu, Zheng and Fo\v{s}ner \cite{xu}. We give a direct argument using positivity of product dual functionals. For the simultaneous choice of transposes we follow Nakahira's three-system argument. We include the details to distinguish positivity of a change of grouping from positivity of a candidate identification with the usual matrix tensor cone.

\begin{lemma}[Product representations]\label{lem:orientation}
In the operational framework of Section~\ref{sec:intro}, suppose local tomography, product purity and positivity of product dual functionals hold. Assume each system, including each composite, has a trace-preserving order isomorphism onto a full Hermitian matrix space with its positive semidefinite cone. There is a simultaneous choice of these representations in which every product of states is the usual complex tensor product up to a unitary conjugation depending on the pair.
\end{lemma}
\begin{proof}
Fix initial representations. Write $P_x=xx^*$ for a unit vector $x$. By dimension multiplicativity a pair of systems of matrix sizes $a,b$ has matrix size $ab$. Its product map extends to a real linear isomorphism
\[
 T:\Herm_a(\C)\otimes_{\R}\Herm_b(\C)\longrightarrow\Herm_{ab}(\C).
\]
Here $T=T_{AB}$ is the operational product in the chosen coordinates. Products of Hermitian basis elements form a real basis of $\Herm_{ab}(\C)$, as one sees by choosing trace-orthonormal bases. We use this identification of vector spaces, leaving the operational cone on the domain unspecified. The adjoint below is for the real trace pairing. The equality $u_{AB}=u_A\otimes u_B$ gives $\Tr T(X\otimes Y)=\Tr X\Tr Y$ and hence trace preservation on the whole space.

\emph{Transition probabilities.} For any orthonormal bases of the two factors the $ab$ product projectors $P$ are carried to normalized rank-one projectors $T(P)$. For such a projector $P$, put $F_P=(T^{-1})^*P$. The functional $Z\mapsto\Tr(P T^{-1}Z)$ is nonnegative on every positive output $Z$ by the product dual assumption. Thus $F_P\succeq0$ by matrix self-duality, without any positivity assumption on $T^{-1}$ for the usual tensor order. Furthermore,
\[
 \sum_P F_P=(T^{-1})^*I=I,\qquad
 \Tr(F_P T(Q))=\Tr(PQ)=\delta_{PQ}
\]
for projectors $P,Q$ in this basis. A positive contraction accepting a unit vector with certainty fixes it, and one accepting it with probability zero annihilates it. For distinct basis labels their output vectors are therefore eigenvectors of the same Hermitian effect for different eigenvalues. The $ab$ rays form an orthonormal basis of the output, so $F_P=T(P)$ for each label. Every product projector belongs to such a basis and they span, so $(T^{-1})^*=T$. In particular $T$ preserves all trace inner products.

\emph{Phases on each slice.} By a unitary on the output, fix the standard product basis projectors. The output ray of $P_x\otimes P_y$ then has a unit representative $v$ with $|v_{ij}|=|x_i y_j|$. By a further diagonal unitary make the output of the two uniform positive unit vectors the uniform positive unit vector. For each fixed basis vector $e_j$ in the second factor, the map $P_x\mapsto T(P_x\otimes P_{e_j})$ stays in column $j$. It preserves transition probabilities and fixes the basis rays. It also fixes the uniform positive ray in that column, since its squared overlap with the full uniform vector is $1/b$, the maximum in that column.

Here is the elementary form of the resulting symmetry. On each two-coordinate plane the linear map on Hermitian matrices fixes the diagonal and acts orthogonally on the real two-dimensional off-diagonal space. Indeed the supported projectors span that plane's Hermitian matrices and their images stay supported there. Invariance of the uniform projector fixes the real direction of the off-diagonal entry, since no other pair contributes to that entry. Hence each entry is preserved or conjugated. The choices agree on every triple because for a rank-one matrix the cyclic product of three entries is real nonnegative for all input phases. Explicitly, write $d_{ik}\in\{1,-1\}$ for the phase sign on the pair $i,k$. The cyclic phase is
\[
 d_{ik}(\theta_i-\theta_k)+d_{kh}(\theta_k-\theta_h)
 +d_{hi}(\theta_h-\theta_i).
\]
It must vanish modulo $2\pi$ for every choice of phases. Its coefficients are therefore zero, forcing the three signs to coincide. In dimension two there is just one pair. This gives either $x$ or $\bar x$ on the entire column. The same reasoning applies to each row, with the size-one case automatic.

\emph{Agreement across slices.} Write $x^{(0)}=x$, $x^{(1)}=\bar x$. Testing the output against all columns $T(P_z\otimes P_{e_j})$ determines its column projector as $|y_j|^2P_{x^{(\epsilon_j)}}$, and testing against rows determines the row projector as $|x_i|^2P_{y^{(\eta_i)}}$. For inputs with no zero entries we obtain
\[
 \frac{v_{ij}v_{kl}}{v_{kj}v_{il}}
 =\frac{x_i^{(\epsilon_j)} x_k^{(\epsilon_l)}}{x_k^{(\epsilon_j)} x_i^{(\epsilon_l)}}
 =\frac{y_j^{(\eta_i)} y_l^{(\eta_k)}}{y_l^{(\eta_i)} y_j^{(\eta_k)}} .
\]
For $i\ne k$ and $j\ne l$, the middle expression depends only on $x$ and the last only on $y$. Both equal one on strictly positive real inputs. Varying the phase of $x_i$ forces $\epsilon_j=\epsilon_l$, and varying that of $y_j$ forces $\eta_i=\eta_k$. Write $p_{AB},q_{AB}$ for these common signs. Dividing $v_{ij}$ by $x_i^{(p_{AB})}y_j^{(q_{AB})}$ gives a unit scalar independent of $i$ by the column projectors and independent of $j$ by the row projectors. Hence there is just one overall phase. Continuity includes zero entries. If one matrix size is one, the other slice already gives this formula, with the irrelevant exponent set to zero. Undoing the output unitary and using spanning, the pair map has the form
\begin{equation}\label{eq:orientation}
 T_{AB}(X\otimes Y)=U_{AB}
   \big(\tau^{p_{AB}}X\otimes\tau^{q_{AB}}Y\big)U_{AB}^* ,
\end{equation}
where $\tau$ is transpose, and exponents are taken modulo two.

\emph{Agreement across systems.}
Choose one reference type $R$ of size at least two, available by the distinguishable-bit assumption. Use distinct positions even if two or three types coincide. In the following exponent calculations addition is modulo two. Put
\[
 t_X=p_{RX}+q_{RX}\quad(r_X>1),\qquad t_X=0\quad(r_X=1).
\]
This assigns a sign to \emph{every} type, including $R$ and types that are composites. For a grouping $\pi$ of $R,A,B$, write $G_\pi$ for the iterated product map from the common real tensor space in that order to matrices on the output of $\pi$. Include a permutation of input coordinates for the route $(RB)A$. Since $\tau\circ\operatorname{Ad}_U=\operatorname{Ad}_{\bar U}\circ\tau$, where $\operatorname{Ad}_U(X)=UXU^*$, equation~\eqref{eq:orientation} gives
\[
 G_\pi=\operatorname{Ad}_{V_\pi}\circ
 (\tau^{s_R^\pi}\otimes\tau^{s_A^\pi}\otimes\tau^{s_B^\pi})
\]
with a unitary $V_\pi$ absorbing any matrix permutation. The exponents are
\[
\begin{array}{c|ccc}
 \pi&s_R^\pi&s_A^\pi&s_B^\pi\\ \hline
 R(AB)&p_{R,AB}&q_{R,AB}+p_{AB}&q_{R,AB}+q_{AB}\\
 (RA)B&p_{RA,B}+p_{RA}&p_{RA,B}+q_{RA}&q_{RA,B}\\
 (RB)A&p_{RB,A}+p_{RB}&q_{RB,A}&p_{RB,A}+q_{RB}
\end{array}
\]
where a comma separates types when one is composite.

The essential positive map is $G_{\pi'}G_\pi^{-1}$. On products it is the prescribed regrouping and interchange in the output representations. Products span by local tomography, so the equality holds on the entire space. The circuit identification and its inverse preserve the full output cones. Neither $G_\pi$ nor its inverse has been assumed positive for the usual tensor order.

Removing the two unitary conjugations leaves a tensor of transposes with exponents $s_i^{\pi'}+s_i^\pi$. If these differ at two nontrivial positions, take the projector on $(|00\rangle+|11\rangle)/\sqrt2$ in two-dimensional subspaces of those positions and a real basis projector at the remaining one. This is a test matrix for positivity in the output coordinates. Its image has eigenvalue $-1/2$, a contradiction. Thus every relative sum $s_i^\pi+s_j^\pi$ for two nontrivial positions is independent of the route.

Compare the first row with the second on $R,A$, and with the third on $R,B$. We obtain
\[
 t_{AB}+p_{AB}=t_A\quad(r_A>1),\qquad
 t_{AB}+q_{AB}=t_B\quad(r_B>1).
\]
In particular repeated copies require no special choice of reference orientation. Replacing every representation $S_X$ by $\tau^{t_X}S_X$ changes the exponents of $T_{AB}$ to $t_{AB}+p_{AB}+t_A$ and $t_{AB}+q_{AB}+t_B$. Both vanish on nontrivial positions, and transposition is the identity in size one. This is a change of coordinates, with no claim that physical transposition is allowed.

Finally any two iterated identifications, after the prescribed reassociation or permutation of outputs, agree on simple tensors and hence everywhere. This is coherence of the conjugation maps. Scalar phases of the implementing unitaries are immaterial.

\end{proof}

\subsection{Transformations and instruments}

\begin{proposition}[From transitive filters to quantum theory]\label{prop:finish}
Under $\LT+\Pbase$, if every $\Fil_A$ acts transitively on the interior, the theory is complex quantum theory.
\end{proposition}
\begin{proof}
Fix $A$. Take $C=C_A$ and $K=C_{AA}$, homogeneous by hypothesis also for the doubled system. Local tomography gives the full tensor space. Parallel composition gives product states, the swap, and \eqref{eq:lift}. Proposition~\ref{prop:dual} identifies all positive functionals with elements of physical effect cones, so products of dual functionals are positive on $K$. This verifies every hypothesis of Theorem~\ref{thm:square}. Its local conclusion and Lemma~\ref{lem:nosimplex} give a single $H_{r_A}$, including the trivial ray when $r_A=1$. Alternatively, once simplicial faces are excluded one may go directly from Proposition~\ref{prop:two} to Lemma~\ref{lem:complex}.

\emph{Product coordinates and discarding.}
In a matrix representation the deterministic functional is $X\mapsto\Tr(HX)$ with $H$ positive definite by strict positivity. The transformation $X\mapsto H^{1/2}XH^{1/2}$ makes it trace. Apply Lemma~\ref{lem:orientation} using Lemma~\ref{lem:pad} and Proposition~\ref{prop:dual}, on \emph{all} systems. Write $S_A$ for the resulting representation and put
\[
 D_{AB}=\operatorname{Ad}_{U_{AB}^*}S_{AB}.
\]
This is an order isomorphism onto the full positive matrix cone with $D_{AB}(x\otimes y)=S_A(x)\otimes S_B(y)$. For an event $K:A\to C$ write $M=S_C K S_A^{-1}$. Checking on products and extending by linearity gives
\begin{align*}
 D_{CB}(K\otimes\id_B) D_{AB}^{-1}&=M\otimes\id,\\
 S_B(u_A\otimes\id_B) D_{AB}^{-1}&=\Tr_A .
\end{align*}
The tensor product of two events follows by the same calculation. The unitaries in $D$ are coordinate identifications. Their use does not assume the availability of unitary gates.

\emph{Normalized Choi correspondence.}
Let $a=r_A$. On two copies take $|\phi_a\rangle=a^{-1/2}\sum_{j=1}^a|jj\rangle$ and $\Phi_a=|\phi_a\rangle\langle\phi_a|$. The state $D_{AA}^{-1}\Phi_a$ is an available pure preparation with either marginal represented by $I_a/a$, since $D_{AA}$ is onto and preserves trace and extreme rays. No entangling transformation is needed for this inference.

For \emph{any} real linear map $M$ on Hermitian inputs with Hermitian outputs, extend it complex linearly, using $Z=X+\mathrm iY$ with $X,Y$ Hermitian. In output--reference order its normalized Choi matrix \cite{choi} satisfies
\begin{align}
 J_M&=(M\otimes\id)\Phi_a
   =a^{-1}\sum_{i,j} M(|i\rangle\langle j|)\otimes|i\rangle\langle j|,\label{eq:choiv3}\\
 M(X)&=a\,\Tr_{\rm ref}\!\left[J_M(I_C\otimes X^{\mathsf T})\right],
 \qquad \Tr_C J_M=a^{-1}(M^* I_C)^{\mathsf T} .\nonumber
\end{align}
Here $I_C$ is the identity of size $r_C$ and $M^*$ is the trace adjoint. Both identities follow by contraction of matrix units. In particular $J_M$ determines the map, including for rectangular input and output sizes.

If $J_M\succeq0$, decompose it into terms $vv^*$. Each vector has the form $(L\otimes I_a)|\phi_a\rangle$ for a unique $r_C$-by-$a$ matrix $L$. The inverse formula gives a sum of maps $X\mapsto LXL^*$, hence complete positivity for arbitrary matrix amplifications. Conversely, complete positivity gives $J_M\succeq0$. This proves the criterion using only a copy of $A$ as a physical test system, even if some other matrix sizes are absent. For such maps trace nonincrease is equivalent to $M^*I_C\preceq I_a$, or $\Tr_C J_M\preceq I_a/a$.

\emph{Physical events in both directions.}
A physical event applied to one half of the resource gives a positive substate. Summing over the full test gives the unchanged reference marginal $I_a/a$ by causality. The complementary outcomes are positive, so the stated marginal inequality holds for the event. Conversely, for any completely positive trace-nonincreasing $M$, set $z=D_{CA}^{-1}J_M$. The two identities for product coordinates show that $z$ meets the exact domination condition of Lemma~\ref{lem:refine}. In the coordinates on the reference, its marginal is $\Tr_C J_M\preceq I_a/a$, including when this inequality is strict on only part of the support. That lemma gives an actual event with this image on the resource. Equation~\eqref{eq:choiv3} identifies its matrix action with $M$, and Lemma~\ref{lem:local} identifies events with the same action. No rescaling or limiting implementation occurs.

\emph{One test for the entire family.}
Let $(M_i)_{i=1}^n$ be completely positive with trace-preserving sum. Then $\sum_i\Tr_C J_{M_i}=I_a/a$ and each marginal is dominated by $I_a/a$. Take a flag type $D$ with preparations $f_i$ distinguished by a physical measurement $(b_i)$, so $b_i(f_j)=\delta_{ij}$. Tensor powers of the given bit and coarse-graining of unused strings suffice. Put $z_i=D_{CA}^{-1}J_{M_i}$ and form, with the canonical reordering to $CDA$,
\[
 \xi_{CDA}=\sum_i (z_i)_{CA}\otimes(f_i)_D .
\]
This is an available normalized state. Each nonzero term is prepared with probability $\Tr J_{M_i}$ after normalizing its $CA$ component, and zero terms may be omitted. Its last marginal is the reference marginal of the resource. Lemma~\ref{lem:steer} therefore realizes $\xi$ by one channel $A\to CD$ on the first copy. Measuring $D$ returns $z_i$ in branch $i$, so injectivity gives the prescribed family in a single instrument. For $n=1$ this also realizes every trace-preserving completely positive map as a channel. Conversely, a physical test sums to a channel by coarse-graining and has completely positive branches as just proved.

Finally, the maximum number of perfectly distinguishable states is $a$. The projectors onto an orthonormal basis attain it by Proposition~\ref{prop:dual}. For the converse, if $0\preceq E\preceq I$ accepts $\rho$ with certainty then $(I-E)^{1/2}\rho^{1/2}=0$, and if it rejects $\sigma$ with certainty then $E^{1/2}\sigma^{1/2}=0$. Thus distinguishable states have mutually orthogonal supports. This verifies the informational dimension used in \cite[Definition~28 and Lemma~E2]{nakahira}.

\end{proof}

\subsection{Proof of the reconstruction theorem and consequences}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For $(1)\Rightarrow(3)$ apply Theorem~\ref{thm:homogeneous} to every system, including the doubled systems, and then Proposition~\ref{prop:finish}. The inputs of Lemma~\ref{lem:orientation} concern the separate representations and product dual functionals. They are obtained before invoking the Choi correspondence.

For $(3)\Rightarrow(2)$, equality of standalone statistics fixes the action of a channel on all density matrices, hence its full linear action. The representation identifies operational events with these maps, giving $\LT$. For $\rho=\sum_{i=1}^k\lambda_i|e_i\rangle\langle e_i|$ on its support, $\sum_i\sqrt{\lambda_i}\,e_i\otimes e_i$ is a unit purification vector on a copy. This uses the onto product coordinates, so the corresponding projector is an actual pure preparation.

For two purifications on a common auxiliary, take the \emph{same} support eigenbasis of $\rho$ in both expansions, also for degenerate eigenvalues. With unit representatives $\psi,\varphi$, put
\[
 f_i=\lambda_i^{-1/2}(\langle e_i|\otimes I)\psi,\qquad
 h_i=\lambda_i^{-1/2}(\langle e_i|\otimes I)\varphi .
\]
The marginal identity gives orthonormality of each family. Components on the kernel vanish because their squared norms are zero. Completing both families to bases yields a unitary taking $f_i$ to $h_i$. Conjugation by it and by its inverse are actual channels by (3). Product compatibility implements the comparison on the auxiliary alone, in particular on every doubled type. Finally $(2)\Rightarrow(1)$ follows by taking the auxiliary to be the copy in the existence clause.

\end{proof}

For a face $F$ of a matrix cone write $r(F)$ for the dimension of its support, the span of the ranges of its matrices.
\begin{corollary}[Binary compression and boundary comparison]\label{cor:binary}
Under $\LT+\Pbase$, normalized pure-state sets are closed. For any pure $p,q\in P_A$ and $0<t<1$,
\begin{equation}\label{eq:binary}
 r\big(\face_{C_A}(tp+(1-t)q)\big)=
 \begin{cases}1&p=q,\\2&p\ne q.\end{cases}
\end{equation}
Every pure extension of this mixture has the same complementary support rank. For every common first marginal, including a boundary marginal, a reversible comparison channel exists between any two pure self-purifications.
\end{corollary}
\begin{proof}
The face generated by a positive matrix consists of all positive matrices supported on its range, by domination by a scalar multiple of the generator. In the trace representation pure states are rank-one projectors, a compact set. The support of a strictly positive mixture is the span of the two ranges. The Schmidt decomposition gives equality of the two support ranks and unitary comparison as above.
\end{proof}
The conclusion about reversible comparison is existential. For example a replacement channel can convert two product purifications with pure first marginal while destroying all other input information.

\section{Scope and comparison}
A state-dependent auxiliary suffices at every use of existence. We never take a limit in a varying auxiliary space. All generators are obtained after the varying auxiliary has been eliminated from the description of the maps. The theorem imposes no bound on the number of types. It makes no assertion about infinite-dimensional systems or the dynamics selected by a particular Hamiltonian.

\paragraph{Comparison with universal extensions.}
Chiribella \cite[Principles~3 and~5]{universal} connects tomography to the preparation of extensions, and ensemble steering has a geometric interpretation in \cite{bgw}. Lemma~\ref{lem:steer} applies these ideas. The same pure resource realizes every extension of its marginal via a deterministic channel. This yields both the closed cone in Proposition~\ref{prop:closed} and the equality of conditional cones in Lemma~\ref{lem:recover}.

\paragraph{Relation to the two reconstructions of Nakahira.}
The table lists the requirements before taking consequences under local equivalence.
\begin{center}\small
\begin{tabular}{@{}p{.22\linewidth}p{.31\linewidth}p{.39\linewidth}@{}}
\toprule
Postulate & Existence & Comparison at equal marginal\\
\midrule
CDP \cite{cdp} & State-dependent auxiliary & Reversible on any common auxiliary\\[.4em]
Equivalent system \cite{nakahira} & Fixed equivalent copy & Reversible on that copy\\[.4em]
$\Pbase$ here & State-dependent auxiliary & Channel on the second $X$ for every doubled type $XX$\\
\bottomrule
\end{tabular}
\end{center}
The implications from either reversible formulation to the ordinary one use, respectively, restriction to copies or transport along the fixed equivalence. The converse in this paper passes through the quantum representation. Comparison on doubled types entails comparison across different auxiliary types after padding. The substantive change is the absence of a reversibility requirement on each witness. In particular the two ordered witnesses need not compose to the identity.

\paragraph{Dependence on physical effects.}
The dependency table identifies how the operational construction supplies the two positivity conditions for the geometric theorem. The order matters. Using arbitrary positive functionals in the steering argument would introduce a circular dependence. All functionals used for steering come from physical flag measurements. Only after the order-unit orbit fills the dual interior do we use products of arbitrary dual functionals on the square. In particular the second inclusion of \eqref{eq:sandwich} is an explicit hypothesis in Theorem~\ref{thm:square}. For its operational application, Proposition~\ref{prop:dual} supplies this inclusion via parallel composition. Local tomography alone would only guarantee separation by physical product tests.
\begin{center}\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{.26\linewidth}>{\raggedright\arraybackslash}p{.32\linewidth}>{\raggedright\arraybackslash}p{.33\linewidth}@{}}
\toprule
Step & Required input & What it establishes\\
\midrule
Lemma~\ref{lem:pad} & Local equivalence and ordered comparison & Padding for already existing pure extensions\\
Lemmas~\ref{lem:steer}--\ref{lem:refine} & Exact existence on composites and padding & Physical steering and refinement on either cut\\
Proposition~\ref{prop:closed} & Faithfulness and a closed marginal face & Closedness by an inverse image of cones\\
Lemmas~\ref{lem:recover}--\ref{lem:program} & A face embedding with references & Pure extensions available for comparison after a constant output\\
Theorem~\ref{thm:exposure} & A readable bit and exact cancellation & Infinitely many pure control states\\
Proposition~\ref{prop:generators} & Opposite secants and a common subsequence & Both $e^{tY}$ and $e^{-tY}$ in the cone of rescaled events\\
Theorem~\ref{thm:homogeneous} & Open and relatively closed dual orbit & Homogeneity on every composite and full effect cones\\
Lemmas~\ref{lem:frame}--\ref{lem:balance} & Lifted local filters and both product inclusions & Equal dimensions on opposite pairs\\
Lemma~\ref{lem:orientation} and Proposition~\ref{prop:finish} & Triple composites and a common flagged extension & Compatible products and normalized instruments\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{Where exactness matters.}
The extension bearing ensemble flags must have precisely the marginal of the resource in Lemma~\ref{lem:steer}. An approximating marginal would not trigger the comparison axiom. In Theorem~\ref{thm:exposure} a small error on a control state cannot be substituted for the exact cancellation in \eqref{eq:cancel}. Finally, closing a cone of rescaled events does not make a normalized family into a test. Proposition~\ref{prop:finish} realizes the whole family with one channel and a flag measurement.

\paragraph{Conclusion.}
Ordinary comparison yields recoverable embeddings and then a transitive action by postselected filters. The classification of a homogeneous tensor square supplies the complex structure. Reversibility at a common auxiliary is recovered as an existence statement for a suitable converter. No continuity estimate for near-equal marginals enters the reconstruction. Optimization of the trace distance between conversions in the resulting matrix theory presupposes the channel and effect identifications just proved.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\appendix
\section{The direct route with a purifying copy}\label{app:copy}
This alternative shows where the equality of dimensions simplifies the proof. It is independent of the control-state construction in Section~\ref{sec:program}. We retain the notation of Section~\ref{sec:operational}. Throughout the appendix assume $\LT+\Pbase$, with $\W$ in place of $\Pbase$ where indicated. Lemma~\ref{lem:teleport} uses the exact steering identity \eqref{eq:both}. The appendix is not an input to Theorem~\ref{thm:homogeneous}.

\begin{lemma}[Invertible correlations]\label{lem:teleport}
If a pure state on $AB$ has both marginals internal, $L$ is a linear isomorphism and a positive multiple of $L^{-1}$ is realized by a joint effect on $BA$. If $L_1,L_2$ come from two such states on the same pair, then
\[
 L_2L_1^{-1}\in\Fil_A,\qquad
 L_2^{\mathsf T}(L_1^{\mathsf T})^{-1}\in\Fil_B .
\]
When $\dim V_A=\dim V_B$, internality of the first marginal suffices.
\end{lemma}
\begin{proof}
Both maps in \eqref{eq:both} are onto when both marginals are internal. For equal dimensions surjectivity of $L$ alone implies invertibility. Then the right-hand face in \eqref{eq:both} spans $V_B$ by effect separation, so $\beta$ is internal.

On systems $A_1B_2A_3B_4$, the pure product $\Psi_{12}\otimes\Psi_{34}$ purifies the internal state $\rho\otimes\beta$ of the outer pair. For some $p>0$, $p\Psi_{14}\le\rho\otimes\beta$. Steering gives an effect $M$ on the inner pair with
\[
 (\id_1\otimes M_{23}\otimes\id_4)(\Psi_{12}\otimes\Psi_{34})=p\Psi_{14}.
\]
Represent the effect by $[M(x)](y)=M(y\otimes x)$ for $x\in V_A$, $y\in V_B$. Contracting gives $LML=pL$, hence $M=pL^{-1}$. Preparing the second resource and using the effect for the first gives a positive multiple of $L_2L_1^{-1}$. Interchange the resources for the inverse and swap the parties for the other assertion.
\end{proof}

This is the postselected teleportation construction of \cite{cdp,nakahira}, with steering supplied by ordinary comparison. It also explains why the purifying dimension enters the direct proof.

\begin{proposition}[Physical homogeneity under self-purification]\label{prop:filter}
Under $\LT+\W$, $\Fil_A$ is transitive on $\intt C_A$ for every $A$.
\end{proposition}
\begin{proof}
Choose pure self-purifications of internal normalized $\rho,\sigma$. By Lemma~\ref{lem:teleport}, $L_\sigma L_\rho^{-1}\in\Fil_A$. It takes $\rho=L_\rho u_A$ to $\sigma=L_\sigma u_A$. Positive scalar maps handle arbitrary interior points.
\end{proof}

\begin{corollary}[Reversibility at internal marginals]\label{cor:rev}
Under $\LT+\Pbase$, if $\Psi$ and $\Phi$ are pure self-purifications of the same internal state, any channel $T$ on the second copy taking $\Psi$ to $\Phi$ is reversible.
\end{corollary}
\begin{proof}
The comparison clause gives a channel $S$ taking $\Phi$ back to $\Psi$. Then $(\id\otimes ST)\Psi=\Psi$. The invertibility of the correlation map implies $(ST)^*=\id$, hence $ST=\id$ on $V_A$. Equal finite dimensions imply $TS=\id$ as linear maps. Local equivalence upgrades these identities to operational equalities. Thus $S$ is a physical inverse.
\end{proof}


\begin{thebibliography}{99}
\small
\bibitem{hardy} L. Hardy, \emph{Quantum Theory From Five Reasonable Axioms}, \href{https://arxiv.org/abs/quant-ph/0101012}{arXiv:quant-ph/0101012} (2001).

\bibitem{cdp2} G. Chiribella, G. M. D'Ariano, and P. Perinotti, Informational derivation of quantum theory, \emph{Phys. Rev. A} \textbf{84}, 012311 (2011). \href{https://arxiv.org/abs/1011.6451}{arXiv:1011.6451}.

\bibitem{masanes} L. Masanes and M. P. M\"uller, A derivation of quantum theory from physical requirements, \emph{New J. Phys.} \textbf{13}, 063001 (2011). \href{https://arxiv.org/abs/1004.1483}{arXiv:1004.1483}.

\bibitem{cdp} G. Chiribella, G. M. D'Ariano, and P. Perinotti, Probabilistic theories with purification, \emph{Phys. Rev. A} \textbf{81}, 062348 (2010). \href{https://doi.org/10.1103/PhysRevA.81.062348}{doi:10.1103/PhysRevA.81.062348}.

\bibitem{nakahira} K. Nakahira, \emph{Two Operational Principles Single Out Quantum Theory}, \href{https://arxiv.org/abs/2605.23217v2}{arXiv:2605.23217v2} (21 November 2026 revision). Preprint.

\bibitem{barnum2023} H. Barnum, C. Ududec, and J. van de Wetering, \emph{Self-duality and Jordan structure of quantum theory follow from homogeneity and pure transitivity}, \href{https://arxiv.org/abs/2306.00362}{arXiv:2306.00362} (2023, revised 2026).

\bibitem{bw} H. Barnum and A. Wilce, \emph{Local tomography and the Jordan structure of quantum theory}, \href{https://arxiv.org/abs/1202.4513v2}{arXiv:1202.4513v2} (2013).

\bibitem{ono} K.~Ono and S.~Umekawa, \emph{Bayesian retrodiction singles out quantum theory}, \href{https://arxiv.org/abs/2612.22818v1}{arXiv:2612.22818v1} (2026). Supplementary material, Theorem~S5.25.

\bibitem{camp} F.~Campidell and T.~Netzer, \emph{Purifications for Convex Cones}, \href{https://arxiv.org/abs/2607.28202v1}{arXiv:2607.28202v1} (2026).

\bibitem{bgw} H. Barnum, C. P. Gaebler, and A. Wilce, Ensemble steering, weak self-duality, and the structure of probabilistic theories, \href{https://arxiv.org/abs/0912.5532}{arXiv:0912.5532} (2009).

\bibitem{ishi} H. Ishi and T. Nomura, An irreducible homogeneous non-selfdual cone of arbitrary rank linearly isomorphic to the dual cone, in \emph{Infinite Dimensional Harmonic Analysis IV}, pp. 129--134, World Scientific (2009), \href{https://doi.org/10.1142/9789812832825_0008}{doi:10.1142/9789812832825\_0008}.

\bibitem{ishimatrix} H. Ishi, Matrix realization of a homogeneous cone, in F. Nielsen and F. Barbaresco (eds.), \emph{Geometric Science of Information}, Springer, Cham, pp.~248--256 (2015).

\bibitem{chua} C. B. Chua, \emph{Carath\'eodory number of homogeneous convex cones}, \href{https://arxiv.org/abs/2511.17051v2}{arXiv:2511.17051v2} (6 July 2026 revision). See Theorem~2.1 and Section~2.1.

\bibitem{universal} G. Chiribella, Process tomography in general physical theories, \emph{Symmetry} \textbf{13}, 1985 (2021). \href{https://arxiv.org/abs/2109.12067v3}{arXiv:2109.12067v3}.

\bibitem{xu} J.~Xu, B.~Zheng, and A.~Fo\v{s}ner, Linear maps preserving tensor products of rank-one Hermitian matrices, \emph{J. Aust. Math. Soc.} \textbf{98}, 407--428 (2015). \href{https://doi.org/10.1017/S1446788714000603}{doi:10.1017/S1446788714000603}.

\bibitem{choi} M.-D.~Choi, Completely positive linear maps on complex matrices, \emph{Linear Algebra Appl.} \textbf{10}, 285--290 (1975). \href{https://doi.org/10.1016/0024-3795(75)90075-0}{doi:10.1016/0024-3795(75)90075-0}.

\bibitem{li2} Y. Li, \emph{Optimal Conversion of Quantum Purifications and the Fidelity-Induced $T$-Metric}, QR-02, version~5, companion manuscript.
\bibitem{li3} Y. Li, \emph{Quantum Reconstruction from Dense Purification and Pure-State Transitivity}, QR-03, version~1.4, companion manuscript.
\bibitem{li4} Y. Li, \emph{Dense Purification and the Limits of Quantum Reconstruction}, QR-04, version~5, companion manuscript.

\end{thebibliography}
\end{document}